\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,geometry,xcolor,capt-of}
\definecolor{ink}{HTML}{173C57}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Gordon--Martino, Bellamy--Thiel and Bonnaf\'e Conjectures on Calogero--Moser Spaces}}
\usepackage{enumitem,needspace}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{result}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\V}{V}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eu}{\mathsf{eu}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\CM}{\mathsf{CM}}
\newcommand{\Lus}{\mathsf{Lus}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Refls}{\operatorname{Ref}}
\newcommand{\Rouq}{\mathsf{Rouq}}
\newcommand{\zz}{\mathbb Z}
\newcommand{\arx}[1]{arXiv:#1}
\numberwithin{equation}{section}
\title{\Large\bfseries The Gordon--Martino, Bellamy--Thiel and Bonnaf\'e\\[3pt] Conjectures on Calogero--Moser Spaces}
\author{Dongzhe Zheng}
\date{}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\maketitle
\vspace{-1.55em}
\begin{abstract}
We prove Martino's refinement conjecture for every finite complex
reflection group and give a character formula for Calogero--Moser
families at every parameter. For finite Coxeter groups and real
parameters, these families coincide with Lusztig families, as
conjectured by Gordon and Martino, and the cuspidal families coincide,
as conjectured by Bellamy and Thiel. For finite Coxeter groups at arbitrary
complex parameters, each conjugacy class of parabolic subgroups labels
at most one symplectic leaf. Bellamy and Thiel also conjectured that
the closure order is given by inclusion of parabolics. This already
fails for the dihedral group of order twelve when exactly one of its
two parameters is zero. We determine the closure order and count the
branches of each leaf closure along every smaller leaf.
We also prove Bonnaf\'e's normalization conjecture for finite Coxeter
groups when the automorphism is trivial or a parameter-preserving
diagram automorphism. The proofs of the family comparisons use exact
computer calculations for exceptional groups.
\end{abstract}
\section{Introduction}
In a finite Weyl group the irreducible characters fall into families
defined by induction from parabolic subgroups. In the equal-parameter
case one can also read these families from the two-sided
Kazhdan--Lusztig cells. Gordon and Martino \cite[\S1.3]{GM} proposed in
2007 that the same partition could be read from a finite map of
algebraic varieties. In their picture a family is a point of a fibre,
and the size of the corresponding two-sided cell is the length of
the fibre at that point.

A point of this fibre can itself be a symplectic leaf.
Bellamy and Thiel \cite{BT} predicted that the point leaves are
precisely the families that cannot be obtained from a proper
parabolic by Lusztig's truncated induction, up to sign. A point leaf
for a parabolic group in turn determines a leaf of the original variety.
For finite Coxeter groups the conjugacy class of an occurring
parabolic subgroup determines a unique leaf, but inclusion between
such subgroups need not give a specialization of leaves. To decide
which specializations occur we pass to the normalization of a leaf closure.
In 2021 Bonnaf\'e \cite{Auto} conjectured that this normalization is
again a Calogero--Moser space, for a group acting on the fixed space
of the parabolic. We identify it together with its
quadratic Hamiltonians. This brings the incidence question back to
a character calculation, now for a smaller group.

\subsection{Families and the zero fibre}
Let $W$ be a finite complex reflection group on a complex vector space $V$.
A reflection $s$ fixes a hyperplane pointwise and has moving eigenvalue
$\epsilon_s=\det_V(s)\ne 1$. Write $\Refls(W)$ for these elements and
$c=(c_s)$ for a complex class function on them. The Calogero--Moser
space $X_c(W)$ is the spectrum of the centre of the rational Cherednik
algebra $H_{0,c}(W,V)$. Its two polynomial subalgebras give a finite
map
\[
 \Upsilon_c:X_c(W)\longrightarrow V/W\times V^*/W .
\]
The closed points over $(0,0)$ are the fixed points of the grading torus,
which acts with opposite weights in the two sets of variables. These
points correspond to the blocks of the restricted algebra and so define
a partition $\CM_c$ of the set $\Irr W$ of irreducible characters
\cite{EG,Gor,BR}. A part is a \emph{Calogero--Moser family}. Below we
also use the partition into \emph{Rouquier families}, the blocks of a
cyclotomic Hecke algebra over the localization specified in
Section~\ref{sec:algebra}. Both partitions make sense for complex
reflection groups.
For a label $A$, write $\chi_A$ for its character and set
\[
 e_A=\frac{1}{\dim A}\sum_{s\in\Refls(W)}\epsilon_s c_s\chi_A(s),
 \qquad (\Psi^d V^*)(w)=\tr(w^d\mid V^*).
\]
The first number is the value of the Euler element $\eu$. The second formula
defines the $d$th Adams operation on the dual reflection character.
Join distinct $A,B$ if $e_A=e_B$ and
\begin{equation}\label{link}
   \langle\chi_B,\chi_A\Psi^d V^*\rangle_W\ne0
\end{equation}
for some positive integer $d$, in either order. It suffices to take
$d\le\exp W$, the least common multiple of the element orders.
The inner product is conjugate linear in the first variable.

\begin{result}\label{char}
For every $W,c$ the connected components of this graph are the Calogero--Moser families.
Every Rouquier $k^\sharp$-family lies in a single such component, where
$k=\kappa(c)$ and $k^\sharp_{\Omega,j}=k_{\Omega,-j}$ in the convention of
\eqref{param}.
\end{result}
For $G_{29},\ldots,G_{37}$ our proof of the second assertion uses the
symmetrising trace theorem of the preprint \cite{BMM}. The first
assertion does not depend on it.

Martino \cite{Mar} proposed the refinement in Theorem~\ref{char} together
with equality at a generic parameter. We use the parameter convention
of \cite[Conj.~5.11]{BoT}. Thiel \cite{Thiel} disproved generic equality
in $G_{25}$. In $G_{32}$ we find another strict refinement, with $85$
generic Rouquier families and $79$ generic Calogero--Moser families.

Bonnaf\'e and Thiel \cite[\S5.E]{BoT} report the refinement for the
infinite series $G(m,p,n)$. Their Theorem~5.15 proves it for the
exceptional groups with the possible exceptions of
$G_{16},\ldots,G_{22}$ and $G_{29},\ldots,G_{37}$.
Sections~\ref{sec:ico} and~\ref{sec:schur} cover these two ranges.
The character formula requires a separate argument even when
refinement was known, since containment of a Rouquier family does
not determine the whole Calogero--Moser family.

For example the two halves of the proof can be seen in type $E_8$.
For a partition $\mathcal P$ write $\mathcal P\preceq\mathcal Q$ if
each part of $\mathcal P$ lies in a part of $\mathcal Q$.
Take the common parameter nonzero. Subscripts on $\mathcal A$ bound $d$
in \eqref{link}, and $\mathcal Z$ denotes common fibres of the indicated
central functions. The numbers below the braces count parts.
\[
 \underbrace{\mathcal A_1}_{78}\preceq
 \underbrace{\mathcal A_5}_{46}\preceq
 \CM_c\preceq
 \underbrace{\mathcal Z(\eu,Z_8)}_{46}\preceq
 \underbrace{\mathcal Z(\eu)}_{37}.
\]
Here $Z_8$ is obtained by applying a linear shear to a root invariant
of degree eight. The implication from an Adams edge to a common block has
a uniform proof with two Koszul differentials. The converse uses the
Shephard--Todd classification. We give the character and hyperplane
computations, including the inputs from known tables, in
Sections~\ref{sec:exc}--\ref{sec:cusps}. Section~\ref{sec:computations}
summarizes the calculations and the checks on their outputs.

The graph also determines the scheme length of the zero fibre
at a point labelled by a family $\mathcal F$. It is
$\sum_{A\in\mathcal F}(\dim A)^2$. We recall the graded calculation in
Proposition~\ref{prop:fibrelength}. In particular an Euler value need
not determine either a point or its multiplicity. In $E_8$ the Euler
value zero occurs on a singleton and on a family of seventeen labels.
The eighth-degree invariant separates them. Only one of the two points
is cuspidal.

\subsection{Cuspidal families and leaves}
For the rest of the introduction $W$ is a finite Coxeter group on its
complexified geometric representation. A family is CM-cuspidal if the
associated point is a zero-dimensional symplectic leaf. Lusztig families
are defined using constructible characters. Their notion of cuspidality
uses truncated induction of whole families, recalled in
Section~\ref{sec:cox}.
\begin{result}\label{coxresult}
For every real reflection parameter, the Calogero--Moser and Lusztig
partitions coincide. Their cuspidal families coincide as sets of characters.
For every complex reflection parameter each conjugacy class of parabolic
subgroups labels at most one symplectic leaf.
\end{result}
The assertion about families is the character formulation of the
Gordon--Martino conjecture \cite[Conj.~5.12]{BoT}. Bonnaf\'e and Thiel \cite[\S5.E and Thm.~5.15]{BoT} record
the previously known cases and prove the comparison in $H_3$ and $F_4$.
The outstanding cases were $H_4,E_6,E_7,E_8$.
In the equal-parameter
case, each two-sided cell affords the sum of the matrix coefficient
spaces of the characters in its family \cite[\S2]{Ge}. The length above
is therefore the cardinality of the cell, as predicted in \cite{GM}.
At unequal parameters we use Lusztig's constructible characters
throughout. In particular the theorem makes no assumption about the
existence of an asymptotic algebra for an arbitrary weight function.
The other two assertions answer Conjectures B and D(a) of
Bellamy and Thiel \cite{BT}.

A parabolic subgroup is a point stabilizer in $V$. Its class $[P]$ occurs
as a label precisely when $P$ has a cuspidal point in its own essential
representation, with the restricted parameter. Write $L_P$ for the
corresponding leaf. Its dimension is $2\dim V^P$. If $L_Q$ meets
$\overline{L_P}$, some conjugate of $P$ lies in $Q$. The converse was
proposed in \cite[Conj.~D(b)]{BT}. For $W=I_2(6)$ take the two
parameters $1,0$ and let $P$ be generated by a zero-parameter reflection.
The following arrows record strict inclusion and specialization respectively.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 [1]\longrightarrow [P]\longrightarrow [W]
 &\hspace{1em}&
 L_P\longleftarrow L_1\longrightarrow L_W .
\end{array}
\]
The surface $L_P$ is closed. The value of a quadratic Casimir on it is $9$,
whereas it is zero on $L_W$. We also give equal-parameter examples in
$H_3$ and $E_7$.

\subsection{Normalization and incidence}
The example suggests looking for the obstruction on the surface
itself. More generally, away from the smaller strata a leaf has a
cotangent chart with a finite group action. This group is called the
relative group. In the absence of twisting it is $N_W(P)/P$ acting on
$V^P$. The coefficients of the quadratic Hamiltonians on the chart
determine the parameter of the normalization.

\begin{result}\label{normintro}
Let $\tau$ be a diagram automorphism preserving $c$. The normalization
of each symplectic leaf closure in the reduced fixed variety $X_c(W)^\tau$
is a Calogero--Moser space for its relative group. The isomorphism is
Poisson and grading-equivariant. Formula~\eqref{coeff} gives the parameters.
\end{result}
This proves Bonnaf\'e's Conjecture B \cite{Auto} in the stated range.
The calculation starts on a cotangent chart. Local nilpotence excludes a
possible pole on each hyperplane without a relative reflection. The Fourier
transform then gives a second chart, and their union determines the normal
affine variety.

\begin{result}\label{incintro}
Let $\tau=1$ and let $[P],[Q]$ occur. The number of geometric points of
the normalization of $\overline{L_P}$ above any $x\in L_Q$ is the number
of $Q$-conjugacy classes of subgroups $R\subseteq Q$ conjugate to $P$ in
$W$ that pass the test of Theorem~\ref{incidence} in each irreducible
factor of $Q$. In particular $L_Q\subseteq\overline{L_P}$ precisely when this
number is positive.
\end{result}
The test is the vanishing of a relative Euler value in each factor.
Testing only the sum would lose the obstruction, since nonzero values
from different factors can cancel. In Section~\ref{sec:closure} we turn this
criterion into a list depending only on Coxeter types, ranks and parameters.

\paragraph{Notation.}
We write $U=V^*$, $H=H_{0,c}(W,V)$ and $X_c(W)=\Spec Z(H)$.
A label $A\in\Irr W$ also denotes a representation with character
$\chi_A$ and Euler value $e_A$. We use $q$ for a grading variable
and $Q$ for the Hecke parameter. The mirror parameters are
$k=\kappa(c)$ and $v=k^\sharp$. We write
$\mathcal P\preceq\mathcal Q$ for refinement and $\mathcal A_d$
for the partition defined by the Adams edges of degrees at most $d$.

\begingroup\small\tableofcontents\endgroup
\section{The two differentials}\label{sec:algebra}
Put $U=V^*$. For each reflection $s$, let $\alpha_s\in U$ vanish on its
mirror and let $\alpha_s^\vee$ span the moving line in $V$. Set
$d_s=\alpha_s(\alpha_s^\vee)$. We use the rational Cherednik algebra
$H_{t,c}$ over $\C[t]$ generated by $W$, $U$ and $V$, with the natural
conjugation action, commuting elements within each vector space, and
\[
 [y,x]=t x(y)+\sum_s (\epsilon_s-1)c_s
       \alpha_s(y)x(\alpha_s^\vee)s/d_s \qquad(y\in V,\ x\in U).
\]
Sums indexed by $s$ run over reflections. Write $H=H_{0,c}$.
By the Poincar\'e--Birkhoff--Witt theorem, multiplication identifies $H$
with $\Sym U\otimes\C W\otimes\Sym V$ as a vector space. The positive-degree
invariants in $\Sym U$ and $\Sym V$ are central. Killing both sets gives
the restricted algebra. The degrees of $U,V,W$ are $1,-1,0$. We use a label $A\in\Irr W$ also for a representation affording $\chi_A$.
The heads of the reductions of the standard modules $\Delta(A)$ below
label its simple modules. Their central characters are the grading-fixed
points of $X_c(W)$. We use these facts in the conventions of
\cite[\S\S2,5]{BoT}. The Poisson bracket on the centre is obtained by lifting
elements to $H_{t,c}$, dividing their commutator by $t$ and setting $t=0$.

\subsection{The length of the zero fibre}
We recall the relation between a block and its scheme-theoretic
multiplicity. For $E=V$ or $V^*$ put
\[
 D(E)=\Sym(E)\big/\big\langle(\Sym E)^W_+\big\rangle,\qquad
 f_{A,E}(q)=\sum_{j\ge0}[\!D(E)_j:A\!]q^j .
\]
Here the subscript $+$ denotes elements of strictly positive degree,
the brackets denote the multiplicity of $A$, and the degree on each
coinvariant algebra is ordinary polynomial degree. Denote by $A^\vee$
the dual representation.

\begin{prop}\label{prop:fibrelength}
Let $\mathcal F$ correspond to $x\in\Upsilon_c^{-1}(0,0)$ and write
$B_x$ for the local algebra of this finite fibre. In the grading
of $H$ one has
\[
 \sum_{j\in\mathbb Z}\dim (B_x)_j\,q^j
  =\sum_{A\in\mathcal F} f_{A,V}(q^{-1}) f_{A^\vee,U}(q).
\]
In particular the length at $x$ is $\sum_{A\in\mathcal F}(\dim A)^2$.
\end{prop}
\begin{proof}
Write $\bar H$ for the restricted algebra and
$e_W=|W|^{-1}\sum_{w\in W}w$. The Satake isomorphism identifies
$Z(H)$ with $e_W H e_W$ \cite{EG}. The equations of the fibre are
central, so its coordinate ring is $e_W\bar H e_W$. The idempotent for
the factor $B_x$ acts on $\bar H$ through the corresponding block
idempotent: the primitive idempotent of the fibre algebra maps to the
sum of the blocks with that central point, which is a single block by
the parametrization above. All these idempotents have degree zero
since the torus is connected.

Filter the left module $\bar H e_W$ by the degree in the final
$D(V)$ factor in PBW order, taking degrees at least $j$ in the $j$th
step. Multiplication by an element of $V$ either increases that degree
or, in commuting past $\Sym U$, leaves it unchanged. The degree-$j$
quotient is induced from $D(V)_j$ with $V$ acting by zero, placed in
grading degree $-j$. The last averaging idempotent identifies
$(\C W\otimes D(V)_j)e_W$ with $D(V)_j$ as a $W$-module.
The quotient therefore consists of restricted standard modules with
multiplicities $[D(V)_j:A]$. Such a module has simple head labelled by
$A$ and lies wholly in its block. Its underlying graded $W$-module,
before the shift, is $D(U)\otimes A$. Projection to a block and taking
$W$-invariants are exact. Applying both to the filtration gives the
formula. Each coinvariant algebra affords the regular representation,
giving the length at $q=1$.
\end{proof}

\paragraph{Hecke parameters.}\label{par:hecke}
For an orbit $\Omega$ of mirrors let $e_\Omega$ be the order of a pointwise
stabilizer and $\zeta_e=\exp(2\pi i/e)$. Our parameter $k=\kappa(c)$
is defined by
\begin{equation}\label{param}
 \sum_{j\bmod e_\Omega} k_{\Omega,j}=0,\qquad
 c_s=\sum_{j\bmod e_\Omega}\epsilon_s^{j-1}k_{\Omega,j}
 \quad(V^s\in\Omega).
\end{equation}
Write $v_{\Omega,j}=k_{\Omega,-j}$. For a mirror generator of
determinant $\zeta_{e_\Omega}$, let $u_{A,\Omega,j}$ be the multiplicity
of $\zeta_{e_\Omega}^j$ on $A$ divided by $\dim A$. Cyclic orthogonality gives
\begin{equation}\label{euler}
 e_A=\sum_\Omega |\Omega|e_\Omega\sum_j u_{A,\Omega,j}v_{\Omega,j}.
\end{equation}
We may translate all entries of one segment $v_{\Omega,\bullet}$ by a
constant when comparing values. This adds a common scalar and rescales
the corresponding braid generators.

For integral exponents the cyclotomic Hecke relation on a braid
reflection above $\Omega$ has roots
$\zeta_{e_\Omega}^j Q^{v_{\Omega,j}}$. Characters are labelled by Tits
deformation at $Q=1$. After adjoining splitting powers, say $Q=y^a$,
choose a splitting number field $K$ and write $\mathcal O_K$ for its ring
of integers. Rouquier families are the blocks over
\[
 \mathcal R=\mathcal O_K[y^{\pm1},(1-y^m)^{-1}\mid m\ge1].
\]
For complex exponents we use the corresponding group algebra of
the additive subgroup generated by the exponents with the analogous
localization, as in \cite[\S6.5]{BR}. Propositions 6.5.6--7 there allow
an integral representative. Map this finitely generated free abelian group
onto $\zz$ without killing any of the finite list of nonzero elements in
that result. We can preserve any further finite list of nonzero linear
combinations with rational coefficients, after clearing denominators.
The excluded homomorphisms lie on finitely many proper rational
hyperplanes, and we can divide out a common factor. The zero parameter is
handled directly.

\paragraph{Specialization.}\label{par:specialization}
We use the following two hyperplane results. By \cite[(5.5)]{BoT}, the
CM partition at a point is generated as an equivalence relation by the
generic partition and the generic partitions on the CM hyperplanes
through the point. These hyperplanes are among the nontrivial Euler
equalities. For Rouquier families the analogous assertion uses essential
hyperplanes \cite[Prop.~4.5]{ChDeg}, with the integral reduction just
described. Adding further hyperplanes to either list does not change
the rule. An edge in \eqref{link} at a generic point of a hyperplane
persists on that entire hyperplane. At the origin the graph in degree
one is connected. Matrix coefficients of the tensor powers of
the faithful $U$, including the trivial power, form a subalgebra
separating the points of $W$, so span all functions on $W$.

\subsection{A double zero}
For dual bases $x_i$ of $U$ and $y_i$ of $V$ put
\[
 C=\sum_s\epsilon_s c_s s,\qquad \eu=\sum_i x_i y_i+C .
\]
The Euler element $\eu$ is central at $t=0$ by the mixed relation.
The scalar of $C$ on $A$ is $e_A$.
\begin{theorem}[Adams links]\label{adams}
If $e_A=e_B$ and for some integer $d>0$
\[
       \langle \chi_B,\chi_A\Psi^d U\rangle_W\ne 0,\qquad
       (\Psi^d U)(w)=\tr(w^d\mid U),
\]
then $A$ and $B$ are in the same CM family. The inner product conjugates the first argument. Either sign of a nonzero multiplicity in this virtual character suffices.
\end{theorem}

\begin{proof}
Use the \emph{unrestricted} standard module
$\Delta(A)=H\otimes_{\Sym(\V)\rtimes W} A$, with $\V$ acting as zero on $A$.
By PBW this is $\Sym(U)\otimes A$, with $U$ of degree one and $\V$ of degree minus one. A degree-zero central element acts by a scalar since it preserves the generating irreducible in degree zero. That scalar agrees with its scalar on the restricted head.

If the families differ, there is a central element separating their two points by \cite[Lemma 7.2.3]{BR}. Its degree-zero component still separates them, since the points are torus fixed. The two actions of a central element on $\Ext_H^i(\Delta(B),\Delta(A))$ agree by naturality, so these Ext groups vanish in every degree.

For fixed $d>0$ take the graded vector space
\[
 K^i=\Hom_W\big(B,\Sym^{d-i}U\otimes A\otimes\textstyle\bigwedge^i U\big),
 \qquad i\geq 0 ,
\]
using zero for negative symmetric degrees. It has two differentials
\[
 m=\sum_i x_i\otimes\iota_{y_i},\qquad
 \delta=\sum_i y_i\otimes(x_i\wedge -).
\]
The first lowers exterior degree, and is exact by the positive total-degree strand of the polynomial Koszul complex. The second raises exterior degree. Resolve $B$ over $\Sym(\V)\rtimes W$ by the equivariant Koszul resolution of the origin and induce to $H$. PBW gives right freeness, and the induced terms are projective since $\C W$ is semisimple. Applying $\Hom_H(-,\Delta(A))$ gives exactly the direct sum of these $\delta$ complexes over all total degrees including zero. Hence $\delta$ is exact under our assumption of different families.

The crucial extra relation on $K$ is
\[
 m\delta+\delta m=\eu\otimes 1-\sum_s\epsilon_s c_s\, s\otimes s
                   =(e_A-e_B)\id=0 .
\]
Indeed on the exterior algebra one has
$s-1=(\epsilon_s^{-1}-1)(\alpha_s\wedge-)\iota_{\alpha_s^\vee}/d_s$,
as is seen by splitting off the moving line. Inserting the mixed commutator gives the displayed identity, with diagonal action on the second term. This is the usual Koszul--Dunkl calculation, related to \cite{DO,CDM}.

Put $I=\im m$ and $Q=K/I$. These are a subcomplex and quotient for $\delta$.
Exactness of $m$ gives $Q^i\simeq I^{i-1}$ with differential sign reversed.
The long exact sequence for $\delta$ gives
$H^i(Q)\simeq H^{i+1}(I)\simeq H^{i+2}(Q)$. Boundedness forces both complexes to be exact. Thus their dimension polynomials give
\[
 P_d(t)=\sum_i\dim K^i\,t^i=(1+t)\sum_i\dim I^i\,t^i\ \in\ (1+t)^2\mathbb N[t].
\]
This uses the compatibility of the two differentials. Two unrelated exact complexes would not give this conclusion.

Taking the coefficient of $q^d$ after differentiating the series of characters gives
\[
 \left.\frac{\partial}{\partial t}
 \frac{\det(1+tqw\mid U)}{\det(1-qw\mid U)}\right|_{t=-1}
     = \tr\!\left(\frac{qw}{1-qw}\,\middle|\,U\right)
     = \sum_{d\ge 1} q^d\tr(w^d\mid U).
\]
Consequently $P'_d(-1)=\langle\chi_B,\chi_A\Psi^d U\rangle_W$, a contradiction.
\end{proof}

The proof uses the polynomial ring because $m$ is not exact over the
coinvariant ring. It uses only the degree-zero part of the centre,
which acts on $\Delta(A)$ by scalars.

\subsection{Two basic invariants suffice}
We give a converse in terms of singular vectors. It works
for any reflection group of rank $r\ge2$, even when the two chosen
parameters lie entirely over the branch locus. Choose homogeneous basic
invariants $f_1,\ldots,f_r$, put $R=\C[V]^W=\C[f_1,\ldots,f_r]$, and let
\begin{equation}\label{T}
 T_{BA}\colon\Hom_W(B,\Delta(A))\longrightarrow
 \Hom_W(B,\Delta(A)\otimes U),\qquad
 v\longmapsto\sum_i y_i v\otimes x_i .
\end{equation}
Here $x_i,y_i$ are dual bases as above. Harmonic decomposition makes
these free $R$-modules of ranks $\dim A\dim B$ and $r\dim A\dim B$.

\begin{prop}\label{plane}
Keep any two basic invariants free and set the others to zero. Join
distinct $A,B$ if \eqref{T} in either direction drops column rank at
some nonzero point of this plane. The components are the CM families.
The same holds if instead one asks that the maximal minors over $R$ all
vanish or have a common nonconstant divisor.
\end{prop}
\begin{proof}
A rank drop at $a$ gives a nonzero map
$\Delta(B)\to\Delta(A)\otimes_R\C_a$, where $\C_a$ is the residue
field at $a$. Taking $W$-equivariant Hom commutes with specialization
and the image of the generating space is killed by every $y_i$.
A degree-zero central element then has the same value on both labels.
At ramification points this uses the full scheme fibre. In homogeneous
bases all maximal minors are weighted homogeneous. A common nonconstant
homogeneous factor either vanishes on the plane or has a nonzero zero
there, as is seen by substituting $f_i=u^{\deg f_i}$ and
$f_j=v^{\deg f_j}$. The same argument applies if all minors vanish.

Partition the labels into two subsets with no edge of the common-divisor
graph across the partition. In either direction across the partition,
$T_{BA}$ is injective over the fraction field and split injective at
every height-one prime. Consider the complex for
$\Ext_H^\bullet(\Delta(B),\Delta(A))$ beginning with \eqref{T}.
Over $\C(V)$, evaluation at the identity sheet of the generic free orbit
identifies it with a Koszul complex on
$\Hom_\C(B,A)\otimes\bigwedge^\bullet U$. The commuting operators are
\[
 F\longmapsto D_y^A F-FD_y^B,\qquad
 D_y^A(z)=\sum_s\epsilon_s c_s\frac{\alpha_s(y)}{\alpha_s(z)} A(s),
\]
where $A(s)$ denotes the action on $A$. In $\Delta(A)$ one has
\[
 (yf)(z)=\sum_s\epsilon_s c_s\frac{\alpha_s(y)}{\alpha_s(z)}
 A(s)\bigl(f(z)-f(s^{-1}z)\bigr).
\]
This follows from the mixed relation by induction. For an equivariant map
into $\Delta(A)\otimes\bigwedge^i U$, evaluation at $s^{-1}z$ gives
$(A(s)^{-1}\otimes s^{-1})F(z)B(s)$. Wedging by $\alpha_s$ removes
the exterior action, since $s$ acts trivially on $U/\C\alpha_s$.
Commutativity follows also by squaring the differential in degree zero.
There is no simultaneous zero weight after extending scalars to an
algebraic closure, since otherwise there would be a common kernel.
An invertible linear combination now contracts the complex, by composing
its inverse with the corresponding interior product.

In particular a closed vector of degree one over $R$ has a unique
preimage over the fraction field. The local splittings place this same
preimage in every height-one localization. Normality of $R$ and freeness of
the source put it in the source over $R$. Thus both Hom and $\Ext^1_H$
vanish across the partition.

To pass to blocks take $\mathcal B=H/(\Sym(V)^W_+)$ and write $D$ for
the coinvariant algebra of $\Sym V$. Filter the regular left module by
$\Sym U\otimes\C W\otimes D_{\ge j}$. Commuting a generator past the
polynomial factors never lowers the degree of the final $D$ factor.
The subquotients are induced from $\C W\otimes D_j$ with the regular
action on the first factor and $V$ acting by zero, hence are sums of
standards containing all labels in the filtration. Hom and $\Ext^1$
vanish in both directions between the two classes of filtered modules by
induction. Therefore this filtration splits into two filtered summands
according to the partition. The vanishing of Hom makes each summand
stable under all right multiplications. We have a direct sum of two-sided
ideals. The subquotients are free over $R$, so specialization at the
origin preserves the filtrations. The two central idempotents act on the
corresponding restricted standard subquotients as the identity and
separate their heads. This proves both assertions.
\end{proof}

\subsection{Rank two}
\begin{lemma}\label{ranktwo}
In rank two the Adams graph gives the CM partition if supplemented
by edges where $T_{BA}$ has a kernel over the fraction field.
For $e_A=e_B$ such a kernel exists precisely when $D_y^A(z)$ and
$D_y^B(z)$ have a common eigenvalue over an algebraic closure of
$\C(V)$, for $y$ independent of the generic $z$.
\end{lemma}
\begin{proof}
Since $D_z^A=e_A I$, the second assertion is the intertwiner criterion
for two matrices. For the first, work across two components. Unequal
Euler values separate them. For equal values fix positive total degree
$d$ in the complex of Theorem~\ref{adams}. Exactness of $m$ gives
$\dim K^0-\dim K^2=P'_d(-1)=0$ by absence of an Adams edge.
Injectivity of $\delta$ on $K^0$ gives $\delta K^0=mK^2$ by
anticommutation and dimension. Since $m\colon K^1\to K^0$ is onto,
anticommutation now gives $\delta K^1=K^2$. Exactness follows, and
degree zero is empty since the labels differ. Apply the filtration
argument of Proposition~\ref{plane}.
\end{proof}

For $l=\exp W$ in rank two, summation over one period gives
\begin{equation}\label{period}
 \frac{|W|}{l}\sum_{d=1}^l\langle\chi_B,\chi_A\Psi^d U\rangle_W
 =2\dim A\dim B+\sum_s\chi_A(s)\overline{\chi_B(s)}.
\end{equation}
Only the identity and reflections have fixed vectors. In particular
equal normalized reflection characters give an Adams edge at every
parameter. At a generic parameter the Euler partition is therefore the
CM partition.

\begin{example}\label{binaryexample}
Let $\Pi$ be the binary tetrahedral, octahedral or icosahedral group in
$\mathrm{SU}(2)$, put $L=12,24,60$ respectively, and take $W=\mu_L \Pi$,
where $\mu_L$ consists of scalar $L$th roots of unity. Put $d=L/2$.
Let $\sigma$ be trivial except in the octahedral case, where it is
the sign of the image in $S_4$. The formula $\eta(zu)=z^d\sigma(u)$
for $z\in\mu_L$, $u\in \Pi$ defines a quadratic character. If $-I\in \Pi$
acts by $-1$ on $A$, then
\[
       \chi_A\Psi^d U=2\chi_{A\otimes\eta}.
\]
The lifts of a projective involution are conjugate, since
orthogonal half-turns in a Klein four group have anticommuting lifts.
Thus $\chi_A$ vanishes there. On the other axes, of orders $1,3,4,5$
when present, one checks $u^d=\sigma(u)I$. As a reflection fixes a line,
$\eta(s)=1$ whenever $\chi_A(s)\ne0$. Hence the two labels have equal
Euler values and are in the same family for every parameter. Starting
with scalar exponent $-1$ gives partners of exponents $5,11,29$.
\end{example}
\section{The monomial groups}\label{sec:series}
Write $G(m,p,n)$ for the group of monomial $n\times n$ matrices with
entries in $\mu_m$ at the nonzero positions and product of these entries
in $\mu_{m/p}$, where $p\mid m$. The cyclic case is immediate. The Hecke roots having distinct exponents differ by a unit in the Rouquier ring, so a block has constant exponent. Any two
characters with equal Euler value are linked by a suitable power of the
faithful one-dimensional character. We can remove a trivial summand of
the reflection representation throughout. It adds only a scalar multiple
of the trivial character to each Adams operation and a cotangent space
to the Calogero--Moser space, leaving all partitions unchanged.

\subsection{Moving rim hooks and restricting characters}\label{sec:hooks}
Suppose $n\ge3$ and put $b=m/p$, $W'=G(m,1,n)$, $W=G(m,p,n)$.
Extend $c$ by zero on the reflections of $W'$ outside $W$.
Label the characters of $W'$ by multipartitions $\lambda$ with colours
$i\in\zz/m$. Restriction is described by cyclic Clifford theory.
Shifting the colours by $b$ gives the action of the quotient characters.
The constituents of one restriction form a single $W'$-orbit and
a label with free orbit under colour shifts restricts irreducibly.
The Euler scalars are unchanged by restriction.

Suppose first that the transposition parameter is nonzero.
We use the block description of Bellamy and Martino
\cite[Cor.~6.10]{BelG}, \cite[\S\S5.5--5.7]{MarG}.
With the box increment normalized to one, there are charges $s_i\in\C$
of period $b$ for which a block upstairs consists of the labels with the
same multiset
\[
 \{s_i+v-u\mid (u,v)\text{ a box of }\lambda^{(i)}\}_{i\in\zz/m}.
\]
In the notation $a_i,\kappa$ of \cite[\S5.7]{MarG} take $s_i=-a_i/\kappa$.
The constituents of all the restrictions in a block form one block
downstairs, except for a singleton block upstairs fixed by all shifts,
where the different constituents give different singletons.

In each colour mark the positions $s_i+\lambda^{(i)}_j-j$ for $j\ge1$.
Work separately in each coset modulo $\zz$ containing a charge. Truncate
the common occupied tail sufficiently far down and add empty columns
sufficiently far up. The resulting zero-one matrix has prescribed row
sums. Its column sums are equivalent to the multiset above. Each
box of content $a$ moves one mark from $a-1$ to $a$, and
$1-X^{-1}$ can be cancelled in a Laurent polynomial. Conversely any
matrix with these row sums gives partitions by reading each row in
decreasing order. Matrices with prescribed margins are connected by
two-by-two switches. To see this, decompose their differences into
alternating cycles in the bipartite graph. A chord of a long cycle splits
it into two shorter ones. Its present entry decides which of the two to
reverse first, and the second reversal restores that entry. Induction
reduces to squares. Thus our moves remove a rim hook of length $l$
from colour $i$ and add one in colour $j$ across the same interval.

For $D>0$ tensoring by $\Psi^D U$ is given under the wreath product
characteristic map by
\begin{equation}\label{hooks}
 \sum_{l\mid D}\sum_i p_l^{(i-D/l)}\,l
                  \frac{\partial}{\partial p_l^{(i)}} ,
\end{equation}
where $p_l^{(i)}$ denotes a power sum in colour $i$.
An $l$-cycle contributes to $\tr(w^D\mid U)$ exactly when $l\mid D$,
and then contributes $l$ times its cycle colour raised to $-D/l$.
Counting cycles in the power-sum basis and applying character
orthogonality on $\mu_m$ gives \eqref{hooks}. Equivalently one may assign
cycles to the inducing Young subgroups of a multipartition and apply the
ordinary characteristic map in each colour. By the Murnaghan--Nakayama
rule the coefficient for a move is the product of the two rim-hook signs,
given by the parity of the total number of marks strictly inside the
interval on the two rows.

\begin{lemma}
Each switch between distinct shift orbits gives an Adams edge between
some constituents of their restrictions.
\end{lemma}
\begin{proof}
Choose $D/l$ to be a positive representative of $i-j$ modulo $m$.
By Frobenius reciprocity the multiplicity pairing after restriction
is the sum of the pairings upstairs over all translates of the target,
with repetitions. We show that the nonzero terms have one sign.
A contributing move must preserve column sums. Thus the two intervals
coincide. A move on just one row would recover the original label.

Within each residue class of colours modulo $b$ compare the multisets of
entire row patterns before and after the switch. This comparison does
not change under translation of the target. If a changed row cancels
in this comparison, one input pattern has become the other. The rows
then differed only at the two switched columns, and both rows in the
same residue class have been exchanged. In this case every contributing
sign is positive. Otherwise the two input patterns and the two output
patterns are recovered as multisets. The only ambiguity is their matching.
Suppose the two matchings use different pairs $P,Q$ of columns. Both
pairs lie in the set of columns where the input rows differ, and their
symmetric difference is this entire set. Hence they are disjoint and
account for all four differing columns. For the first matching the sign
is determined by the number of endpoints of $Q$ inside $P$, and for the
second by the number of endpoints of $P$ inside $Q$. These numbers
have the same parity, since each is odd exactly for interlacing pairs.
Consequently the restricted multiplicity is nonzero.
\end{proof}

Every constituent can follow such an edge to some constituent at the
other end by conjugation. In every nonsingleton block upstairs there is
a label with free shift orbit. This is clear for $p=1$. Otherwise, if
one residue class of rows contains unequal patterns, put all occurrences
of one pattern in a proper nonempty consecutive interval of the cycle.
Row permutations in this class preserve the margins, and that interval
has trivial stabilizer. If all patterns within each residue class are
equal, a nontrivial switch creates unequal ones in some class.
Taking a free orbit as endpoint now proves connectivity downstairs.
In the singleton exception the given block description already suffices.

If the transposition parameter vanishes, the upstairs block condition
fixes the total numbers of boxes for each value of the axis parameter
(the numbers $a_i$ in \cite[\S5.7]{MarG}). First prescribe the totals
in the separate colour classes modulo $b$. To change the totals within
one axis value, move a box from $i$ to $j$ with $D\equiv i-j\bmod m$.
Every shift of the target has the same change of one box in these
class totals, so only $l=1$ contributes. To rearrange boxes within
a class use $D=b$. Again $l>1$ cannot contribute as $b/l$ would
not be divisible by $b$. All one-box moves have positive signs.
For $p>1$ move the boxes around each cycle to one chosen row, and
move any boxes originally there out and back to obtain a one-row
partition. For $p=1$ remove and replace a corner in the same colour.
These moves connect all orbits to the same label, whose orbit is free
since at least one colour is occupied. The preceding restriction
argument proves connectivity also on this parameter locus.

\subsection{The two-dimensional monomial representations}\label{sec:monoranktwo}
Write $W=G(ed,e,2)$. Group the axis eigenvalue fractions of a label $X$
in a vector $q_X$ indexed modulo $d$. For $d=1$ use the one-entry
vector $(1)$ and assign its exponent value zero. The exchanged-coordinate
reflections form two classes of size $ed/2$ for even $e$, one class of
size $ed$ for odd $e$. Denote their normalized traces by
$t_X,t'_X$ or just $t_X$, respectively.
Dividing the right side of \eqref{period} by $\dim X\dim Y$ gives
\begin{equation}\label{mono}
 2d\,q_X\cdot q_Y+
 \begin{cases}
 (ed/2)(t_Xt_Y+t'_Xt'_Y),&2\mid e,\\
 ed\,t_Xt_Y,&2\nmid e .
 \end{cases}
\end{equation}
The identity term cancels the two subtractions from the axis mirrors.

An edge from the second test of Lemma~\ref{ranktwo} forces equality
of Euler values and a common exponent \emph{value} on every mirror.
Multiply $D_y(z)$ by $\alpha_H(z)/\alpha_H(y)$ for a form
$\alpha_H$ defining the mirror $H$ and a general $y$, and specialize
$z$ to a general point of $H$. The resultant of the two monic
characteristic polynomials still vanishes. The residue is the sum
of $\epsilon_s c_s X(s)$ over the nonidentity elements of the
pointwise stabilizer. Its eigenvalues are the corresponding
$e_\Omega v_{\Omega,j}$.

By restriction to the diagonal subgroup each irreducible is linear or
induced of dimension two. In the latter case the transposition traces
vanish and $q_X=(e_k+e_l)/2$ in the standard coordinate basis, possibly
with $k=l$. Every distinct pair of indices occurs, by induction from
these diagonal exponents. For linear characters the axis index and
the allowed sign on each transposition class can be prescribed independently.
Use the product of the two nonzero entries, the permutation sign, and for
even $e$ the parity of the exponent of the first nonzero entry (both
exponents have the same parity).

We resolve the additional edges just found into Adams paths.
For two linear characters change one sign at a time, then the axis
index. The common-value condition preserves Euler values. For a sign
change \eqref{mono} is $2d$ for even $e$ and $d(2-e)$ for odd $e$.
For an axis change the sign contribution is positive. Two induced
characters sharing an index have positive pairing in \eqref{mono}.
For disjoint pairs $\{k,l\},\{a,b\}$, arrange a common value at $k,a$.
Euler equality forces equal values at $l,b$ as well. Insert the
intermediate pair $\{k,b\}$. For a linear label of index $k$ and a
two-dimensional label $\{l,m\}$ the same argument works, inserting
$\{k,m\}$ if there is no common index and the values at $k,l$ coincide.
This proves the character formula in all monomial cases.

\subsection{Rouquier families in the monomial series}\label{sec:monorouq}
The statement of \cite[Thm.~15.1.1]{BR} for $G(ed,e,n)$ assumes,
when $n=2$, that $e$ is odd or $d=1$. The remaining case is
$W=G(2pd,2p,2)$ with $d>1$, which we treat directly.
Write $a_i,b_j,c'_k$ for the three
segments of $v=k^\sharp$ (the index $k$ here runs modulo $d$).
By \cite[Thm.~4.3, Prop.~4.10]{ChG} we may restrict from
$G(2pd,2,2)$ with exponents $A_i=p a_i$, $B_j=p b_j$,
$C_k=c'_{k\bmod d}$. Its linear labels $L_{ijk}$ have the signs
$(-1)^i,(-1)^j$ and the axis exponent $k$ modulo $pd$. Its two-dimensional
labels $P_{kl}^{\pm}$ have exponents $k,l$ with $0\le k<l<pd$.
These restrict irreducibly. For the latter, the diagonal element
$\operatorname{diag}(\eta,\eta^{-1})$, $\eta$ primitive of order $2pd$,
has distinct eigenvalues $\eta^{\pm(x-y)}$ for inducing exponents
$x,y$ reducing to $k,l$ modulo $pd$. A transposition exchanges the lines.

The Euler value of a restriction, up to a common constant, is
$2d(p\,u_X\cdot a+p\,u'_X\cdot b+q_X\cdot c')$, where $u_X,u'_X$
are the sign fractions in the two transposition classes.
The following list contains the generating relations of the upstairs
blocks in \cite[Thm.~4.3]{ChG}. Dropping the arithmetic restrictions
in the last two cases only enlarges the relation.
\begin{enumerate}
\item The two signs of $P_{kl}^{\pm}$ are linked by their common indices.
\item For $A_0=A_1$ or $B_0=B_1$ flip the corresponding linear sign.
The sign terms in \eqref{mono} cancel each other.
\item For $C_k=C_l$ replace $k$ by $l$ in a linear label or in
$\{k,m\}$. In the first case the sign terms have positive sum, in the
second there is a common index.
\item When $A_i-A_{1-i}+B_j-B_{1-j}+C_k-C_l=0$, the two labels
$L_{ijk},L_{1-i,1-j,l}$ have the same Euler value, and the value of
$P_{kl}^{\pm}$ is their average. Each linear label is linked to the
two-dimensional labels by the positive axis term of \eqref{mono}.
\end{enumerate}
These paths remain valid on intersections. The integral representative
can be chosen to preserve the Euler equalities as well as the Hecke
partition, as explained in Section~\ref{sec:algebra}.
\section{Exceptional reflection groups}\label{sec:exc}
We use the numbering $G_4,\ldots,G_{37}$ of Shephard and Todd.
We treat the icosahedral groups first because the reason for the
refinement can be seen directly in the norms of the mirror multiplicities.
For the other groups the same comparison will use central characters
and Schur elements. The real types $G_{30},G_{35},G_{36},G_{37}$
have a second role in the proof of Theorem~\ref{coxresult}. We defer
their separation by a central element to Section~\ref{sec:moment}.

\subsection{The seven icosahedral groups}\label{sec:ico}
Let $I$ be the binary icosahedral group in $\mathrm{SU}(2)$.
In order $G_{16},\ldots,G_{22}$ the groups have the form
$\mu_L I$ with $L=10,20,30,60,6,12,4$ respectively
\cite[Table~6]{BST}. Each has order $60L$ and acts on $V=\C^2$.
For each $b\in\{2,3,5\}$ such that $2b\mid L$ there is an orbit of
$60/b$ mirrors with cyclic pointwise stabilizer of order $b$.
The projective action has these axis orders, and cancelling
the eigenvalue on one endpoint by a scalar gives a reflection exactly
for the allowed orders.

Write $B[k]$ for the label on which $I$ acts by $B$ and $\mu_L$ by
the exponent $k$ modulo $L$. The parity of $k$ is determined by
$B(-I)=(-1)^k I_B$. The nine labels for $I$ are the symmetric powers
of its defining representation of degrees $0$ to $5$, the conjugates
of degrees $1,2$ under $\zeta_{60}\mapsto\zeta_{60}^7$, and the product
of the defining representation with its conjugate. These characters
can be verified by orthogonality using the arguments $\theta$ of the
eigenvalues and their frequencies
\[
\begin{array}{c|rrrrrrrrr}
 30\theta/\pi&0&30&15&10&20&6&12&18&24\\ \hline
 n_\theta&1&1&30&20&20&12&12&12&12 .
\end{array}
\]
Their squared degrees sum to $120$. If $D_B$ is the multiset of
exponents on $\operatorname{diag}(\zeta_{2b},\zeta_{2b}^{-1})$
obtained from the above tensor descriptions, the multiplicities are
\[
 m_{b,j}(B[k])=\#\{a\in D_B:(k+a)/2\equiv j\bmod b\}.
\]
In this subsection use $u_A=(m_{b,j}(A)/\dim A)_{b,j}$.
By \eqref{euler} we have $e_A=60u_A\cdot v$.

\subsubsection*{A norm constraint in $G_{19}$}
For the full group $L=60$ let $n=\dim A$ and $m=\dim B$. All element
orders divide $60$. Formula~\eqref{period} gives
\begin{equation}\label{balance}
 S(A,B):=\sum_{d=1}^{60}\langle\chi_B,\chi_A\Psi^d U\rangle_W
       =nm(u_A\cdot u_B-1).
\end{equation}
Before division by $60$ an orbit of order $b$ contributes
\[
 nm(60/b)(b\sum_j u_{A,b,j}u_{B,b,j}-1).
\]
Only $d$ congruent to the difference of the two central exponents
can contribute. For $A=B$ the term at $60$ equals two. Hence
\begin{equation}\label{balance2}
       \sum_{b,j}m_{b,j}(A)^2=n^2+2,\qquad \|u_A\|^2=1+2/n^2 .
\end{equation}
The minimum sum of squares in the three segments of lengths $2,3,5$,
each of sum $n$, is attained when entries in each segment differ by
at most one. For $n=1,\ldots,6$ the minima are $3,6,11,18,27,38$.
Thus each segment is as balanced as possible.

If $u_A\ne u_B$, write
$u_A-u_B=t h/\operatorname{lcm}(n,m)$ with $h$ primitive integral
and $t$ a positive integer. Since the entries in each segment of $h$
sum to zero, $N=\|h\|^2/2$ is integral. If $S(A,B)=0$, the two preceding
formulas imply, for $g=\gcd(n,m)$,
\begin{equation}\label{nt}
                     Nt^2=(n/g)^2+(m/g)^2.
\end{equation}
The directions of essential Hecke hyperplanes satisfy
\begin{equation}\label{norms}
 N\in\{1,3,7,13,19,21,31\},\qquad
 N=13\ \Longrightarrow\ h_{2,\bullet}=\pm(2,-2).
\end{equation}

In the six representative Schur elements of \cite[\S6.3]{ChBook},
take the exponent vector of the monomial of each cyclotomic factor,
clear fractional powers, and divide by the common divisor. A root of
unity multiplying a monomial leaves the direction unchanged. Include
all directions, even those that do not become essential. Permutations
within each segment and conjugation supply the remaining Schur elements.
The factor counts by $N$ are
\[
\begin{array}{c|rrrrrrr}
 n\backslash N&1&3&7&13&19&21&31\\ \hline
 1&7&8&6&4&0&2&1\\
 2&8&10&8&0&2&0&0\\
 3&7&3&9&6&3&0&0\\
 4&6&6&4&8&0&4&0\\
 5&3&0&0&0&10&10&5\\
 6&4&6&12&0&0&0&6
\end{array}
\]
For example the $N=13$ factors all have direction
$(2,-2\mid 2,-1,-1\mid 3,-1,-1,-1,0)$ up to signs and these
permutations. A representative monomial, in successive segments
$X,Y,Z$, is $X_0^2Y_0^2Z_0^3/(X_1^2Y_1Y_2Z_1Z_2Z_3)$.

Equation~\eqref{nt} cannot hold for any of these directions.
The values $3,7,19,21,31$ have a prime divisor congruent to $3$ modulo
four, impossible for a sum of two coprime squares. For $N=1$ the
only possible coprime legs at most six are $3,4$. The primitive vector
is supported in one segment, so the other two have identical normalized
multiplicities for dimensions $3,4$. Coprimality forces concentration in
one entry, contradicting balance. For $N=13$ the sum of squares is $13$
or $52$. The latter would require $4,6$, which are not coprime.
Thus $t=1$ and the dimensions are $2,3$ or $4,6$. On the order-two
orbit the normalized difference is $\pm(1,-1)/6$ or zero, incompatible
with \eqref{norms}.

The Euler value is constant on a Rouquier family
\cite[Lemma~6.5.2, (15.1.5)]{BR}. At a generic point of an essential
hyperplane any equality of Euler values holds identically along it.
The calculation proves a direct Adams edge between every two distinct
labels in such a family. For identical Euler forms use
\eqref{balance}--\eqref{balance2} directly. Specialization proves
the refinement at all parameters of $G_{19}$.

\subsubsection*{Restriction to the other six groups}
For $W'=\mu_L I$ extend the exponents by zero on missing mirror orbits.
Every $W$-label restricts irreducibly, and its possible lifts are
related by quotient characters. The Euler value is preserved.
By Frobenius reciprocity a restricted Adams pairing is
\[
 \sum_{\eta\in\widehat{W/W'}}\langle\chi_{B\otimes\eta},\chi_A\Psi^d U\rangle_W.
\]
The central exponents of the targets are distinct. At most one term
survives, so no edge can disappear except by identification of its ends.

We justify the block comparison in this restriction. By
\cite[Lemma~6.3.1]{ChBook} the smaller Hecke algebra $\mathcal H$ embeds
in the specialization $\mathcal A$ for $G_{19}$ in which the missing
generators satisfy the respective power relations of orders $2,3,5$.
Use a common coefficient ring and splitting powers. Extending the
coefficient integers after splitting does not change block idempotents,
since the coordinates of any sum of primitive central idempotents are
in the initial fraction field, whose intersection with the extended
ring is the initial ring. A common power substitution gives the same
assertion by the coset decomposition of the Laurent group ring.
Give each missing generator the degree of the corresponding cyclic
factor of $W/W'$ and the other generators degree zero. The successive
coset bases in the cited lemma, consisting of powers of the removed
generators, have all quotient degrees once. Hence
$\mathcal A^{\widehat{W/W'}}=\mathcal A_0=\mathcal H$. This uses the
diagonal character action on the grading and requires no division by
the index.

The sum of the idempotents in one orbit of blocks upstairs is central
in $\mathcal H$. Restriction and twisting correspond to the ordinary
ones by deformation at $Q=1$. Before Rouquier
localization work at the complete characteristic-zero local ring there.
The split semisimple special fibres give lifts of matrix idempotents.
The ranks of their images compute the restriction multiplicities both
before and after specialization. Consequently all labels of a smaller
block lift to one orbit of larger blocks, and twisting places them in
any chosen member of that orbit. Restrict an Adams path joining two such
lifts. This proves the desired inclusion for $W'$.

\subsubsection*{Separating the icosahedral families}
We now prove the character formula for these groups. Form all distinct
Euler coefficient rows using the multiplicities above, and all primitive
normals obtained by subtracting distinct rows. The generic partition is
already known from \eqref{period}. At each normal merge the labels of equal
Euler value that satisfy \eqref{link}. For $A[i],B[j]$ the test uses only
$1\le d\le60$ with $d\equiv i-j\bmod L$ and reads
\[
    \frac1{120}\sum_{\theta}n_\theta\chi_A(\theta)\chi_B(\theta)
                    2\cos(d\theta)\ne0.
\]
For equal Euler values in distinct components we use the second
criterion of Lemma~\ref{ranktwo}. The last column counts these pairs
separately on each wall. The CM column counts walls where the generic
partition changes.
\[
\begin{array}{c|rrrrr}
 &|\Irr W|&\text{generic parts}&\text{Euler walls}&\text{CM walls}&\text{pairs}\\ \hline
 G_{16}&45&36&250&110&190\\
 G_{17}&90&52&651&236&1090\\
 G_{18}&135&78&1578&463&3645\\
 G_{19}&270&106&3230&764&18000\\
 G_{20}&27&13&18&12&12\\
 G_{21}&54&21&79&43&126\\
 G_{22}&18&7&1&1&0
\end{array}
\]

\paragraph{Separation by determinants.}
Use $\lambda_{b,j}=b v_{b,j}$ with arbitrary common shifts in each
segment. For every mirror $H$ take a defining form $\alpha_H$, and let
$P^A_{H,j}$ be the projector onto the $\zeta_b^j$ eigenspace of its
generator on $A$. Compute
\[
 D_y^A(z)=\sum_{b,H,j}\lambda_{b,j}
       \frac{\alpha_H(y)}{\alpha_H(z)} P^A_{H,j},
 \qquad
 \det\big(D_y^A(z)\otimes1-1\otimes D_y^B(z)\big).
\]
Transposing the second matrix does not change the determinant.
With $y=(0,1)$ and $z=(1,t)$ it suffices to find a single nonzero
specialization of the determinant on each indicated wall.

\begin{enumerate}
\item Form the matrices of $I$ from the unit quaternions. The coordinates
are the signed coordinate vectors, the sixteen sign choices of
$(1,1,1,1)/2$, and the even permutations of
$(0,\pm1,\pm\varphi,\pm(\varphi-1))/2$, where
$\varphi=\zeta_{10}+\zeta_{10}^{-1}$. A quaternion $(q_0,q_1,q_2,q_3)$
has matrix rows $(q_0+q_1\mathrm i,q_2+q_3\mathrm i)$ and
$(-q_2+q_3\mathrm i,q_0-q_1\mathrm i)$.
\item For $u\in I$ of trace $2\cos(\pi/b)$ take $s=\zeta_{2b}u$.
Use a nonzero row of $s-\id$ for $\alpha_H$ and cyclic Fourier
projection for $P^A_{H,j}$.
\item Reduce modulo $65521$, sending $\zeta_{60}$ to a root of order
$60$. On each wall eliminate one parameter whose coefficient is nonzero
modulo the prime. For each pair evaluate the determinant at values of
the free parameters and $t$ for which all denominators are nonzero.
For fixed $t$ a grid of $37$ distinct field elements in each free
parameter suffices to test the polynomial, since its degree is at
most $\dim A\dim B\le36$.
\end{enumerate}
For every pair we obtain a nonzero residue with $t\in\{19,48\}$.
Each such residue proves nonvanishing over the cyclotomic field.
Lemma~\ref{ranktwo} therefore excludes all unlinked pairs as possible
additional edges. The hyperplane rule proves the assertion on
intersections as well.

\subsection{The smaller exceptional tables}\label{sec:small}
For $G_4,\ldots,G_{15}$ and $G_{23},\ldots,G_{28}$ the CM partitions,
Rouquier partitions and character order come from the CHAMP database
\cite{Champ}. The refinement in these cases is \cite[Thm.~5.15]{BoT}.
We check the parameter convention and the direction of inclusion
directly, numbering the ordinary characters from one.
\begin{enumerate}
\item Replace each Rouquier wall by its $\sharp$ transform. To pass
from sum-zero coordinates to coordinates with zeroth entry zero,
subtract the zeroth entry from every entry of its segment. Normalize
each wall to a primitive integral normal with first nonzero entry positive.
\item Compare the generic partitions and the partitions on the union of
the two wall lists, using the generic partition on a missing side.
In one-dimensional parameter spaces treat the origin separately.
For each Rouquier part count the CM parts it meets.
\end{enumerate}
Each Rouquier part meets exactly one CM part. There are $18$ generic comparisons, $507$ shared
walls, $145$ additional CM walls and no additional Rouquier walls.
Refinement is strict at one generic comparison and at $156$ of the
$652$ walls. In $G_{25}$, for instance, the generic CM part
$\{7,23,24\}$ splits into $\{7\}$ and
$\{23,24\}$. In $G_4$ the CM wall $k_{1,2}=0$ corresponds to the
Rouquier wall $k_{1,1}=0$ in the convention with zeroth coordinate zero. Without the index reversal the Rouquier part $\{1,3,5\}$ would cross the CM part $\{1,2,6\}$.

To check the character formula, take the ordinary character table
$T$ in this same ordering, and $U$ the conjugate of the reflection
representation. For each distinct nonsingleton CM part compute the
transitive closure of the undirected edges on its labels using
\begin{equation}\label{newton}
 p_d=\sum_{i=1}^{d-1}(-1)^{i-1} u_i p_{d-i}+(-1)^{d-1}d\,u_d,
 \qquad u_i=\chi_{\bigwedge^i U}.
\end{equation}
These are Newton identities for $p_d=\Psi^d U$, with $u_i=0$ above
the rank. For class sizes $s_j$ the test is
$\sum_j s_j T_{Aj}\overline{T_{Bj}}p_d(j)\ne0$.
All $1328$ distinct nonsingleton parts (identified within each group)
are connected. The largest degrees used in increasing order are
\[
\begin{array}{c|l}
G_4,\ldots,G_{15}&2,4,6,6,6,12,12,12,2,6,12,12\\
G_{23},\ldots,G_{28}&2,1,4,9,3,4 .
\end{array}
\]
Class sizes can be recovered from column norms. To recover exterior
powers from the ordinary table use $\bigwedge^{r-1}U=\det(U)\otimes U^*$
in rank $r$. In rank two the determinant is the unique linear character
$\delta$ with $\delta\overline U=U$ here. In ranks three and four its
values on the generating reflections are $\chi_U(s)-(r-1)$. In rank
four the tensor square has constituents of dimensions $1,6,9$, each
once, so the degree-six constituent is $\bigwedge^2 U$.
For these tests one may reduce the cyclotomic values modulo $65521$
using a root of the prescribed order and its inverse for conjugates.
Orthogonality is checked with the recovered sizes. For the tensor square the multiplicities are at most $16$, so their residues determine them. Only nonzero residues
are used to infer the existence of edges. Theorem~\ref{adams} rules out
any additional edges crossing the supplied CM parts.

\subsection{The high-rank groups and the two ends of a Schur element}\label{sec:schur}
We now address $G_{29},\ldots,G_{37}$. There is a single mirror orbit,
of order $e=3$ for $G_{32}$ and $e=2$ elsewhere. Use the ordinary
characters and factorized Schur elements in the CHEVIE tables
\cite{CHEVIE}. The following argument avoids requiring a complete
Hecke character table of $G_{34}$.

For an integral representative of $v$ set $x_j=Q^{v_j}$, so that the
parameters are $\zeta_e^j x_j$. By \cite[Thms.~2.4, 6.1]{ChDeg} and
\cite[Thms.~1.1, 6.11]{BMM} use the canonical symmetrising trace and
its Schur elements. Write the Schur element of label $i$ as
\[
 S_i=c_i x^{a_i}\prod_f P_f(\xi_f x^{b_f}),
\]
where $c_i$ is a nonzero constant, $P_f$ a cyclotomic factor over
the coefficient field and $\xi_f$ a root of unity. Allow splitting
powers in the exponents. Its least and greatest exponents are
\[
 L_i=a_i\cdot v+\sum_f\deg(P_f)\min(0,b_f\cdot v),\qquad
 H_i=a_i\cdot v+\sum_f\deg(P_f)\max(0,b_f\cdot v).
\]
Both are constant on a Rouquier block. Every nonconstant cyclotomic
factor is a unit in the Rouquier ring, so $S_i$ is associated to
$C_i=c_i\prod_{b_f\cdot v=0}P_f(\xi_f)$.

If $\widetilde\chi_i$ denotes the deformed character, the sum of
the primitive central idempotents for a set $S$ belongs to the Hecke
algebra over $\mathcal R$ precisely when
\begin{equation}\label{wordtrace}
   \sum_{i\in S}\widetilde\chi_i(h)/S_i \in\mathcal R
   \quad\text{for every braid word }h.
\end{equation}
The sum is the trace of the idempotent times $h$, words span
the algebra and the trace form is perfect. Character values on words
lie in the splitting Laurent ring by finiteness and normality.
Consequently a unit $C_i$ isolates a singleton. Form a partition
$\mathcal D$ by removing such singletons and grouping the rest by
$(L_i,H_i)$, with the following additional separation.

In $G_{34}$ the only collisions requiring a finer test are the two
seven-element sets, in the table order,
\[
 \{72,74,129,154,156\}\sqcup\{134,136\},\qquad
 \{73,75,128,155,157\}\sqcup\{135,137\}.
\]
The two pairs on the right have degree $630$, with first harmonic
degrees $11,13$ and $25,23$, respectively. Each is a pair of conjugates
over $K=\mathbb Q(\zeta_3)$. The parameters are signed rational
monomials. Complex conjugation $\sigma$ on coefficients fixing $y$
therefore permutes the deformed characters just as at $y=1$ by
uniqueness of deformation. It preserves the trace. For indices
$134,135,136,137$ the constants $C_i$ are, in order,
$(3-\eta)/2,(3-\eta)/2,(3+\eta)/2,(3+\eta)/2$ with $\eta=\sqrt{-3}$.
All are associated to $\eta$. Write a term of \eqref{wordtrace}
as $g/\eta$ with $g\in\mathcal R$. Adding its conjugate gives
$(g-\sigma g)/\eta\in\mathcal R$, since conjugation is trivial modulo
$\eta$ on $\zz[\zeta_3]$ and fixes the inverted Laurent polynomials.
Thus each pair is a union of blocks. We split it off in $\mathcal D$.

Take the primitive normals obtained from every $b_f$, including
inessential ones. They have coordinate sum zero. For $e=2$ take the
nonconstant representative $(0,1)$. For $e=3$ use $(0,1,10000)$ off
all lines and $(0,w_2,-w_1)$ on the line of normal
$(w_0,w_1,w_2)$. For generic comparisons on the CM side keep only
identical Euler forms, and on each line keep precisely those that
agree on it. Generate the edges by \eqref{newton} in increasing
degree. The table gives the number of Euler parts used, the number
of components, the number of parts of $\mathcal D$, and the largest
degree in the resulting spanning forest. The strings for $G_{32}$
give the sorted absolute values of a primitive normal. All lines in
one row give the indicated counts.
\begin{center}\small
\begin{tabular}{llrrrrrr}
\toprule
Group&Stratum&Cases&$|\Irr W|$&Euler&Components&$|\mathcal D|$&Degree\\
\midrule
$G_{29}$&nonzero&1&37&13&15&15&4\\
$G_{30}$&nonzero&1&34&13&13&13&6\\
$G_{31}$&nonzero&1&59&21&28&28&6\\
$G_{33}$&nonzero&1&40&15&19&19&2\\
$G_{34}$&nonzero&1&169&29&40&40&4\\
$G_{35}$&nonzero&1&25&15&17&17&2\\
$G_{36}$&nonzero&1&60&27&35&35&3\\
$G_{37}$&nonzero&1&112&37&46&46&5\\
\midrule
$G_{32}$&generic&1&102&76&79&85&3\\
&011&3&102&16&16&16&10\\
&112&3&102&27&34&34&9\\
&123&6&102&37&57&65&4\\
&134&6&102&47&71&81&3\\
&145&6&102&55&75&81&3\\
&235&6&102&53&75&81&4\\
\bottomrule
\end{tabular}
\end{center}
The comparison is of sets. Check row orthogonality, the reflection
eigenvalue multiplicities in \eqref{euler} and
$S_i(1)=|W|/\chi_i(1)$. For each part of $\mathcal D$ take the set
of graph component numbers on its members. In every case this set
has size one. Thus $\Rouq_v\preceq\mathcal D\preceq\mathcal A_{10}
\preceq\CM_c$. The specialization rule proves refinement for all
complex parameters.

For generic $G_{32}$ the $85$ parts give the exact Rouquier partition.
Each of the $13$ nonsingletons has size two or three. For each member
$i$ of such a part, testing the ordinary columns gives at least one
$g$ for which $\chi_i(g)/c_i$ is not an algebraic integer. The test
amounts to expanding in the integral basis of $\zz[\zeta_3]$.
If $i$ were a singleton, \eqref{wordtrace} applied to a lift of $g$
would put $\widetilde\chi_i(h)/c_i$ in $\mathcal R$. But
$\mathcal R\cap K[y^{\pm1}]=\mathcal O_K[y^{\pm1}]$, by clearing
monic factors $y^m-1$ and comparing leading coefficients. Evaluation
at $y=1$ now gives a contradiction. Every proper partition of two or
three elements has a singleton. For an explicit difference, labels
$61,49,64$, of degrees $36,24,36$ and first harmonic degrees $7,6,5$,
have the same normalized eigenvalue vector $(1/2,1/4,1/4)$.
The successive degree-one Adams multiplicities are both one.
The Schur monomial of $49$ is $-\zeta_3^2 x_0^{-4}x_1 x_2^3$,
so its generic Rouquier family is a singleton.

\subsection{Separating the remaining complex types}\label{sec:pbw}
To bound CM parts from above for $G_{29},G_{31},G_{33},G_{34}$, set
$r_s=\epsilon_s c_s=1$ by common scaling. For $G_{32}$ use
$r_s=\sum_j\epsilon_s^{-j}v_j$ by \eqref{param}. For each required
degree $d$ take the invariant
\[
 F_d(x,\xi)=\sum_{s:\epsilon_s=\zeta_e}(\xi^t(s-I)x)^d,
 \qquad x\in V,\quad \xi\in V^* .
\]
Take the unique central preimage under PBW truncation to the identity
coefficient, as in \cite[Lemma~3.1, (3.5)]{BoT}. Denote the part
of parameter degree $j$ of its coefficient at $w$ by $Z_{w,j}$.
It has bidegree $(d-j,d-j)$ in $x,\xi$. Start with $Z_{1,0}=F_d$,
all other terms of degree zero equal to zero, and $Z_{1,j}=0$ for
$j>0$. For $w\ne1$ use a basis vector $y$ with $(I-w)y\ne0$ and solve
\begin{align*}
 \xi^t(I-w)y\, Z_{w,j}(x,\xi)
 &=-\sum_s r_s\frac{\alpha_s(y)}{\alpha_s(x)}
 \bigl(Z_{s^{-1}w,j-1}(x,s^t\xi)\\
 &\hspace{43mm}{}-Z_{s^{-1}w,j-1}(s^{-1}x,s^t\xi)\bigr).
\end{align*}
This is the commutation relation with $y$ in PBW order. If
$s^{-1}w=h w'h^{-1}$ use the coefficient at $w'$ with arguments
$(h^{-1}x,h^t\xi)$. At the last step the central character equals
$\sum_{[w]}|[w]|\chi_A(w)Z_{w,d}/\dim A$, by taking the constant
coefficient on both polynomial sides.

The following table gives the number of parts after supplementing the
Euler values with those central scalars.
\[
\begin{array}{c|r|c|r}
 &\text{Euler}&d&\text{parts}\\ \hline
 G_{29}&13&3&15\\
 G_{31}&21&3,4&28\\
 G_{33}&15&3&19\\
 G_{34}&29&3,4&40
\end{array}
\]
For $G_{32}$ the two classes of $40$ reflections are inverse to one
another. Write $\chi_A(s)=a+b\zeta_3$ on the class of determinant
$\zeta_3$ and $f=\dim A$. Since the eigenvalues on $A$ are cube roots
of unity, $a,b$ are integers. Thus the two terms in the Euler value give
\begin{align*}
 e_A&=\frac{40}{f}\bigl((v_0+\zeta_3^2 v_1+\zeta_3 v_2)(a+b\zeta_3)
       +(v_0+\zeta_3 v_1+\zeta_3^2 v_2)(a+b\zeta_3^2)\bigr)\\
    &=\frac{40}{f}\bigl((2a-b)v_0+(2b-a)v_1-(a+b)v_2\bigr).
\end{align*}
Take every nonzero difference of these rational coefficient vectors,
clear denominators, divide by the gcd of the three entries and choose
the sign with first nonzero coordinate positive. This gives $204$
primitive normals, including many that do not occur in the table of
Schur factors. Compare the full coefficient polynomials for the
generic parameter and their values at $v=(0,w_2,-w_1)$ for each
normal $w$. These representatives are taken modulo common translation,
which leaves $r_s$ unchanged. The Euler arrangement contains the
exceptional locus by \cite[\S5.B]{BoT}, and common nonzero scaling
preserves both partitions. This leaves only the origin, where the
graph is connected by the tensor powers of the faithful representation
$U$.
Of the $205$ comparisons, $3$ need only Euler, a further $184$ need
degree four, and $18$ also need degree six. The partitions coincide
with the Adams components in every case. Precisely the $30$ lines
in the preceding table change the generic CM partition.

\paragraph{Arithmetic of the central characters.}
Use reflection matrices in an integral basis over $\zz[i]$ for
$G_{29},G_{31}$ and over $\zz[\zeta_3]$ otherwise. The root matrices,
class words, character rows and exterior characters are those of
\cite{CHEVIE}. Reduce modulo $65521$ with a primitive root of the
indicated order, checking traces on the class representatives and
orthogonality. This reduction is injective on the group. For if
$I+X$ reduces to the identity and has order $m$ prime to the
residue characteristic, the term $mX$ of lowest positive valuation
in the binomial expansion cannot cancel. For each representative and
reflection find a conjugator to the representative of $s^{-1}w$
by following generator conjugations, verifying the matrix identity.
In $G_{34}$ there are $169\cdot126=21294$ such identities.

At each step interpolate separately in $x,\xi$ in homogeneous
monomials of degree $d-j$. Select as many evaluation points as
monomials on each side, avoiding the displayed denominators and
requiring both evaluation matrices to be invertible. The chosen
points can be lifted to the local ring at the reduction prime.
Induction in $j$ shows that the coefficients so recovered are integral
there, because the denominators and the determinants used for
interpolation are units. Thus distinct residues imply distinct
central values in characteristic zero. Equality within each component
follows independently from Theorem~\ref{adams}. For the four real
types left over we give the separating calculation next.

\begin{example}
For $G_{32}$ the 30 real lines give 60 chambers. There is one orbit
of mirrors with pointwise stabilizer of order three. By \cite[(5.9)]{BoT}
the quotient $(V\oplus V^*)/G_{32}$ has $60/3!=10$ projective
$\mathbb Q$-factorial terminalizations up to isomorphism over the
quotient. Here a terminalization is a crepant projective birational
morphism from a normal variety with terminal singularities.
Smoothness is not required.
\end{example}

\paragraph{Products.}
For a direct product the standard and restricted algebras are tensor
products. Tensor products of finite-dimensional commutative local
$\C$-algebras are local, so the block partitions multiply. On the
Hecke side central block idempotents from each factor already separate
different tuples of blocks. Adams operations add on direct sums,
so an edge between distinct labels changes exactly one factor. Within
such a fibre Euler equality is exactly equality in that factor.
It remains to separate the Adams components in the four real types
$H_4,E_6,E_7,E_8$.
\section{The family comparison for Coxeter groups}\label{sec:cox}
For real $c$, twist by a linear character to make the parameters
nonnegative. This is possible independently for the two reflection
classes when present. The two partitions and their cuspidal parts
transform by the same twist \cite[\S2.D, Lemmas 2.5, 3.8]{BT}.
A common positive rescaling leaves them unchanged.

Recall that Lusztig's $\mathbf a$-value is the negative lowest exponent
of the Schur element in the positive weight convention. Use the group
algebra of the ordered additive subgroup of $\mathbb R$ generated by
the weights when they are real. Truncated induction of an irreducible
character from a parabolic subgroup retains, with multiplicities, the
constituents of ordinary induction with unchanged $\mathbf a$-value.
It is extended additively. Starting with the trivial group, constructible
characters are obtained by truncated induction from proper standard
parabolics, optionally followed by tensoring with sign. The components
of the relation of occurring together in a constructible character
are the Lusztig families. One is cuspidal if neither it nor its full
sign twist is obtained bijectively from a family of a proper parabolic
by truncated induction of its members, each image being irreducible
with multiplicity one \cite[\S\S2.C--E]{BT}.

For the ordinary family comparison, \cite[Thm.~2.4]{BT} and
\cite[Thm.~5.15]{BoT} leave $H_4,E_6,E_7,E_8$. Each has one reflection
class. At zero parameter use \cite[Lemmas 2.3, 4.11]{BT}. In the other
case we perform the computation for $c_s=-1$ using the real structure.
The CM partition is unchanged by rescaling the $y$ variables, so that
we may compare the same labels with the positive equal-parameter table.

On products the $\mathbf a$-values add and ordinary induction factors.
In each factor $\mathbf a$ cannot decrease on induction, so truncation
also factors. Constructible characters multiply. For the reverse
inclusion, induce in one factor at a time, absorbing any simultaneous
sign into the already constructed characters of the other factors.
A bijective truncated induction of a whole family on a product must be
bijective factor by factor, since every truncated image is nonempty.
Conversely a bijection in one factor extends by the identity in the
others, with the same convention for signs. On the Cherednik side the
partitions multiply and the symplectic leaves are products. Thus the
cuspidality comparison reduces to irreducibles as well.

\subsection{An eighth moment separates the blocks}\label{sec:moment}
We now take $W$ real in its complexified essential reflection representation, identify $\V$ with its dual by the invariant form and choose each root of squared length 2. Write $\Phi$ for the root system, $\Phi^+$ for a positive system, $x_u$ for the linear form $b\mapsto(u,b)$ and $y_u$ for the generator indexed by $u\in V$. For the equal nonzero parameter normalize $c_s=-1$. Then
\[
 [y_u,x_v]=\sum_{a\in\Phi^+}(u,a)(v,a)s_a,\qquad
 C=\sum_{a\in\Phi^+}s_a .
\]
Here the family labels are unchanged by reversing the sign of the mixed commutator via $y\mapsto-y$. Write $N=|\Phi^+|$.

\begin{lemma}\label{shear}
For $k\ge1$ the element
\[
       Z_{2k}=\frac{1}{|\Phi|}\sum_{v\in\Phi}(x_v+y_v)^{2k}
\]
is central. Its scalar at the point labelled by $A$ is the normalized trace on the generating space of $\Delta(A)$ after projection back to polynomial degree zero. When all roots form a single orbit, one may use just one $v$ inside this trace.
\end{lemma}
\begin{proof}
The map $x_u\mapsto x_u+y_u,\ y_u\mapsto y_u$ is an automorphism because the commutator is symmetric in $u,v$. This is the real reflection group shear of \cite[Remark 3.6.4]{BR}. Apply it to the central invariant polynomial $\sum_v x_v^{2k}/|\Phi|$. Only the weight-zero component contributes at a torus fixed point, and this acts by a scalar read on the generators. The individual summands have conjugate compressions. An individual summand need not be central.
\end{proof}

To compute the scalar, work in polynomial degree zero after applying the word. Start with $1\otimes 1$ in $\Sym(U)\otimes\C W$, reading the power from the right. An $x_v$ multiplies the polynomial. A $y_v$ sends $p\otimes g$ to
\begin{equation}\label{dd}
 \sum_{a\in\Phi^+}(v,a)\frac{p-s_ap}{x_a}\otimes s_a g .
\end{equation}
This follows by commuting $y_v$ past $p$ and using that it kills the generating space. For $p=\prod_{j=1}^r x_{u_j}$ the quotient is the polynomial
\[
  \sum_{j=1}^r (u_j,a)\prod_{i<j}x_{u_i}\prod_{i>j}x_{s_a u_i}.
\]
Keep all words with $k$ letters of each kind and nonnegative polynomial degrees. Group the degree-zero output by conjugacy class $D$ and write $b_{2k,D}$ for the sum of the coefficients in $D$, with no further class size factor. Then
\begin{equation}\label{read}
 z_{2k}(A)=\frac{\sum_D b_{2k,D}\chi_A(D)}{\chi_A(1)} .
\end{equation}
For instance $z_2(A)=4e_A/\dim\V$ for one root orbit, by taking the trace of $\sum_{a>0}a\otimes a$ on the reflection representation. The table gives the nonzero class totals in degree eight. Primes are CHEVIE class labels.

\begin{center}\small
\begin{tabular}{lrrr}
\toprule Class & $E_6$ & $E_7$ & $E_8$\\\midrule
$1$ &28656&53952&123120\\
$2A_1$&807840&2895360&13789440\\
$A_2$&1077120&3339264&13668480\\
$2A_2$&100800&2150400&33868800\\
$D_4(a_1)$&453600&2016000&12700800\\
$A_4$&2721600&17203200&142248960\\
$D_4$&1512000&6451200&38102400\\
$A_2+2A_1$&604800&4838400&50803200\\
$4A_1$&75600&--&--\\
$4A_1'$&--&--&1587600\\
$4A_1''$&--&302400&--\\
$A_3+A_1$&907200&--&101606400\\
$(A_3+A_1)'$&--&537600&--\\
$(A_3+A_1)''$&--&8064000&--\\\bottomrule
\end{tabular}
\end{center}

\subsection{A comparison by ordinary characters}\label{sec:compare}
Let $\mathcal A_d$ be the connected components on $\Irr(W)$ obtained using all Adams links up to $d$. Let $\mathcal Z$ denote equal values of $(e_A,z_8(A))$ in the three $E$ types and just $e_A$ in $H_4$. Write $\preceq$ for refinement. The preceding proofs give
\[
             \mathcal A_6\preceq\CM\preceq\mathcal Z .
\]
The following counts are computed separately. The middle six columns give the numbers of components after each Adams operation.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Adams components, central values and Lusztig families.}\label{tab:components}\smallskip

\begin{tabular}{lrr|rrrrrr|rr}
\toprule
Type & $|\Irr|$ & $|\eu|$ & 1 & 2 & 3 & 4 & 5 & 6 & $|\mathcal Z|$ & $|\Lus|$\\
\midrule
$H_4$ &34 &13&19&19&17&15&15&13&13&13\\
$E_6$ &25 &15&19&17&17&17&17&17&17&17\\
$E_7$ &60 &27&45&39&35&35&35&35&35&35\\
$E_8$ &112&37&78&62&52&48&46&46&46&46\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}
Equality of the two outer counts in the refinement proves that both sides recover the CM partition. We compare the \emph{sets} in $\mathcal A_6$ with the Lusztig table, since equal counts alone would not identify that partition.

\paragraph{Character and root calculations.}
Use the ordinary tables of \cite{CHEVIE}. In each type let $T_{ij}$ be the value of ordinary character $i$ on class $j$ of size $s_j$. Denote the row for $\bigwedge^i U$ by $u_i$. Use the exterior reflection characters and the generic Hecke rows specialized at parameter one. The sign partner of a compressed row is recovered by the parity of the representative word as specified by the same table. The check includes row orthogonality, degrees, and group order. In $H_4$ the coefficient ring is $\mathbb Z[\phi]$ with $\phi=(1+\sqrt5)/2$.

\begin{enumerate}
\item Find the reflection column by size $N$ and reflection character $\dim\V-2$. Read $e_i=N T_{i,s}/T_{i,1}$. Starting with no edges, for $d=1,\ldots,6$ use pointwise multiplication of class functions to form
\[
 p_d=\sum_{i=1}^{d-1}(-1)^{i-1}u_i p_{d-i}+(-1)^{d-1}d\,u_d ,
\]
where $u_i=0$ past the rank. These are Newton identities. Join indices $l,m$ of equal $e$ if $\sum_j s_j T_{lj}T_{mj}p_d(j)\ne0$. All the characters here are real. Record a spanning tree inside each component, with edge degree and signed inner product.
\item Independently, evaluate \eqref{read}. To reproduce the class totals, use the $E_n$ Cartan matrix with edges $1$--$3$, $2$--$4$, $3$--$4$--$\cdots$--$n$. Starting with the simple roots, add a simple root whenever its pairing is negative. This generates the positive roots by the root string property. Form reflection matrices in this basis. Distinguish classes using the traces of $g^j$ and the counts of roots fixed and negated by $g^j$ for $1\le j\le n$. The resulting tuples distinguish the representatives in each table.

Between consecutive letters $y_v$ insert an arbitrary run of $x_v$'s, discarding a term only if its degree cannot return to zero with the letters left. At a prefix with chosen roots $a_1,\ldots,a_l$ take the subgroup generated by reflections orthogonal to $v,a_1,\ldots,a_l$. It fixes the current polynomial and conjugates the subsequent calculations, preserving class totals. It therefore suffices to take one root line per orbit for the next letter and multiply by the orbit size. Changing the sign of its representative leaves \eqref{dd} unchanged. This procedure needs no assertion that the subgroup is the full stabilizer. Reversing the monomial order and orbit choices and replacing the initial root give the same totals.
\item Take the ordinary character indices in the CHEVIE family lists, discarding additional unipotent labels and empty intersections. Sort each part and the list of parts. Compare with the sorted components of the graph. This list is used only for the last comparison. 
\end{enumerate}
This proves the first assertion of Theorem~\ref{coxresult}.

\begin{remark}
The target partition can also be found without the principal-series family labels.
Write the equal-parameter Schur element of $A$ as $f_A Q^{-a_A}+\cdots$ in $Q=v^2$. Group characters by $(a_A,a_{A\otimes\sgn})$. Each group is a union of families by sign stability of the partition and \cite[Remark 2.11(a), Prop.~4.4]{Ge}.

In $E_7$ and $E_8$ only, separate each character with $f_A=1$ as a singleton. Any left cell representation containing it is exactly $A$ by \cite[Cor.~4.7]{GeL}. All left cells in its two-sided cell contain the unique special character, which must thus be $A$. So all these representations are $A$, and the family is a singleton by \cite[Thms.~2.8, 4.6, 4.7]{Ge}.

Read $-a_A$ and $f_A$ from the leading monomial of the factored Schur element (the remaining factors have constant coefficient one). Compute $b_A$ as the first occurrence in the graded coinvariant algebra using $\prod_j(1-q^{d_j})/\det(1-qw\mid U)$ for the basic degrees $d_j$. This equals the first occurrence in the symmetric algebra since the coinvariant ideal is generated by positive-degree invariants.

In type order $H_4,E_6,E_7,E_8$ the first grouping gives $13,17,29,42$ groups. The singleton step gives $13,17,35,46$. Each remaining group contains exactly one character satisfying $a_A=b_A$, and the sets agree with the first identification. Every family must have its own special character by \cite[Thm.~4.6]{Ge}, including in $H_4$. Thus none of the groups can split further.
\end{remark}

\Needspace{18\baselineskip}
\begin{proof}[Proof of Theorem~\ref{char}]
Theorem~\ref{adams} puts each Adams component inside a CM family.
It remains to connect every CM family and to place every Rouquier
family inside a component. The table gives the sections proving these
two assertions. The row for rank one includes the cyclic groups.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Group & Character formula & Rouquier refinement\\
\midrule
Rank one & \S\ref{sec:series} & \S\ref{sec:series}\\
$G(m,p,2)$ & \S\ref{sec:monoranktwo} & \S\ref{sec:monorouq}\\
$G(m,p,n)$, $n\ge3$ & \S\ref{sec:hooks} & \S\ref{sec:monorouq}\\
$G_4$--$G_{15}$, $G_{23}$--$G_{28}$ & \S\ref{sec:small} & \S\ref{sec:small}\\
$G_{16}$--$G_{22}$ & \S\ref{sec:ico} & \S\ref{sec:ico}\\
$G_{29},G_{31},G_{32},G_{33},G_{34}$ & \S\ref{sec:pbw} & \S\ref{sec:schur}\\
$H_4,E_6,E_7,E_8$ & \S\S\ref{sec:moment}--\ref{sec:compare} & \S\ref{sec:schur}\\
\bottomrule
\end{tabular}
\end{center}

In the last two rows the central characters separate all distinct
components. The comparison with the Schur elements is needed only for
refinement. Where the checks are made at general points and on
hyperplanes, the specialization rule of Section~\ref{sec:algebra}
applies to the CM and Rouquier partitions separately. Every path
obtained on a hyperplane persists under further specialization.
At zero all labels are connected in degree one.
The table exhausts the irreducible reflection groups.
The product argument at the end of Section~\ref{sec:exc} and removal of
trivial summands in Section~\ref{sec:series} complete the proof.
\end{proof}

\paragraph{Separating equal Euler values.}
Below $\phi_{d,b}$ denotes degree $d$ and first harmonic degree $b$. It suffices to list one representative per part of each split Euler fibre for $e\ge0$. Negative $e$ follows by twisting by sign because every product in degree eight contains four reflections.
\begin{center}\small
\begin{tabular}{ccll}
\toprule Type& $e$ & representatives $(d,b)$ & $z_8$ in the same order\\ \midrule
$E_6$&6&$(24,6),(60,5)$&$79056,3456$\\
$E_7$&15&$(105,6),(168,6),(210,6)$&$(710400,1516800,1248000)/7$\\
&3&$(84,12),(105,12),(210,10)$&$(221952,598272,-46848)/7$\\
$E_8$&24&$(175,12),(525,12)$&$663552,1244160$\\
&12&$(700,16),(840,14)$&$165888,20736$\\
&8&$(2835,14),(6075,14)$&$-26624,59392$\\
&6&$(3200,16),(4200,15)$&$68688,-3888$\\
&0&$(70,32),(2100,20)$&$0,290304$\\
\bottomrule
\end{tabular}
\end{center}
For $E_8$ all moments of orders two, four and six together with $e$ still give 37 parts. The eighth separates all nine outstanding pairs of parts, including the possible extra label $2100_y$ in \cite[proof of Thm.~4.6]{Ciu}. In the opposite direction the edge joining $\phi_{4,1}$ and $\phi_{4,7}$ of $H_4$ has degree six and inner product one. Thus both bounds are attained in these particular tests.

\subsection{Sharp degree bounds}\label{s:sharp}
The exponent of a group can be a considerable overestimate for the
degree needed in \eqref{link}.

\begin{cor}
The least degree bound valid simultaneously for all exceptional
irreducible complex reflection groups and all parameters is $30$.
For $G(m,1,n)$ with $m,n\ge2$ the least bound uniform in the parameter
is $\max\{m,n\lfloor m/2\rfloor\}$.
\end{cor}
\begin{proof}
The preceding tables use degrees at most $12$ outside
$G_{16},\ldots,G_{22}$. In these seven groups the exponent divides
$60$. Replacing $d$ by $60-d$ reverses an edge by duality and
$d=60$ gives no edges. For sharpness take in $G_{19}$ the defining
binary representation of $I$ at scalar exponents $1$ and $31$.
The normalized mirror multiplicities agree, with half the mass in
each of two adjacent entries per segment. These are the only labels
with these multiplicities. The degree must be even, the
degrees four and six have three nonempty positions in the order-three
segment, and the other binary representation gives nonadjacent
entries at order five. For the defining representation the order-three
and order-five segments fix the scalar exponent modulo $6$ and $10$,
respectively. Thus at generic parameter the block has exactly two
members and any joining degree is $30$ modulo $60$.

In the wreath product a switch of length $l$ in \eqref{hooks} costs at
most $l\lfloor m/2\rfloor$, since we may reverse its direction.
With zero transposition parameter the one-box moves cost at most
$m$. Here the upstairs block description applies also at $n=2$
\cite[Thm.~5.5]{MarG}. To see the first bound is necessary, at
nonzero transposition parameter choose two colours at cyclic distance
$\lfloor m/2\rfloor$ with charge zero. Give all other colours charges
nonintegral and distinct modulo $\mathbb Z$. The multiset
$\{0,\ldots,n-1\}$ occurs only for a single row of length $n$ in
one of the two colours. Two nonempty partitions would repeat zero,
and a second row would introduce a negative content. A joining degree
must transfer the entire hook. Finally, at zero transposition
parameter with distinct axis values, put all boxes in one colour.
Distinct partitions of $n$ lie in the same block, and a term of
\eqref{hooks} preserving the colour has $m\mid D/l$. Thus no degree
less than $m$ suffices.
\end{proof}

\section{Cuspidal points and their parabolics}\label{sec:cusps}

For a point $x$ of $X_c(W)$ with maximal ideal $\mathfrak m_x$ write $H_x=H/\mathfrak m_x H$. The number of its simple modules up to isomorphism at a grading-fixed point is the size of the corresponding family. Its simple modules are precisely those restricted simple modules with that central character. By \cite[\S5.5]{Bel}, if the leaf of $x$ is labelled by $P$, then
\[
             H_x\simeq \operatorname{Mat}_{[W:P]}((H_P)_p)
\]
where $H_P$ denotes the corresponding Cherednik algebra for $P$, and $p$ is a cuspidal point of the Cherednik space of $P$ in its essential representation. In particular the size of the family at $x$ must be the size of a cuspidal family of $P$. The trivial group contributes size one.

At a point leaf the Euler value must vanish. In an orthonormal basis put
\[
  e=\tfrac12\sum x_i^2,\qquad f=-\tfrac12\sum y_i^2,\qquad
  h=\tfrac12\sum(x_i y_i+y_i x_i).
\]
At $t=0$ these are central and $h=\eu$. In the deformation with $t$ restored, the reflection terms cancel in $[e,y_i]=-tx_i$ and $[f,x_i]=-ty_i$. Thus $[e,f]=th$ and $\{e,f\}=h$ on the centre. A point leaf kills all Poisson brackets. A singleton cannot be cuspidal in positive rank. A singleton corresponds to a smooth point by \cite[Thm.~1.4]{BT}, and the smooth locus is symplectic.

The following table treats the remaining four types after the reductions in \cite[Thm.~8.7]{Bon} with identity automorphism. In the third column we allow the trivial parabolic. The second column lists the sizes of all families of Euler value zero.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Sizes of Euler-zero families and possible proper sources.}\label{tab:sizes}\smallskip

\small\begin{tabular}{lrrl}
\toprule
Type & sizes at zero & possible sizes from proper $P$ & label in the large family\\ \midrule
$H_4$ & 16 & $1,2$ & $\phi_{6,12}$\\
$E_6$ & 5 & $1,3$ & $\phi_{80,7}$\\
$E_7$ & 2 & $1,3,5$ & $\phi_{512,11}$\\
$E_8$ & $17,1$ & $1,2,3,5$ & $\phi_{4480,16}$\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
For $H_4$ the only possible nontrivial proper sources are $I_2(5)$ and $H_3$, both with two labels in their cuspidal family. In the $E$ diagrams a nonempty subdiagram with no type $A$ component must be connected since it must use the unique branch vertex in every component. A type $A$ factor has no cusp at nonzero parameter. The only proper $D$ type of rank at most seven admitting a cusp is $D_4$, with three labels (split $0,1,2,3$ into two unordered pairs in the symbol classification of \cite[Thm.~7.3]{BT}). Proceeding in increasing rank adds $E_6,E_7$ as indicated. Thus each large family is necessarily cuspidal. For the $E$ types the Lusztig list in \cite[Thm.~4.5]{Ciu} gives exactly these families, including the 17-element part of $E_8$.

\paragraph{Noncrystallographic check.}
Table~\ref{tab:hcusps} lists truncated inductions giving every other Lusztig family of $H_3,H_4$ up to sign. Write $\sigma,\sigma'$ for the reflection character of $I_2(5)$ and its conjugate. An entry $(d,b)$ stands for $\phi_{d,b}$. The input for each row is a whole family, and the output is given in the same order.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Truncated induction in the noncrystallographic types.}\label{tab:hcusps}\smallskip
\small
\begin{tabular}{cccll}
\toprule
Type & $a$ & source & labels & output\\\midrule
$H_3$ &0&$1$&$1$&$(1,0)$\\
&1&$I_2(5)$&$\sigma,\sigma'$&$(3,1),(3,3)$\\
&2&$A_1^2$&$\sgn$&$(5,2)$\\
$H_4$ &0&$1$&$1$&$(1,0)$\\
&1&$I_2(5)$&$\sigma,\sigma'$&$(4,1),(4,7)$\\
&2&$I_2(5)\times A_1$&$(\sigma,\sigma')\boxtimes\sgn$&$(9,2),(9,6)$\\
&3&$H_3$&$(4,3),(4,4)$&$(16,3),(16,6)$\\
&4&$A_2\times A_1$&$\sgn$&$(25,4)$\\
&5&$I_2(5)$&$\sgn$&$(36,5)$\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}
Use the ordinary characters and $a$-values of \cite{CHEVIE}. At each displayed $a$ only the indicated targets occur. The $a=1$ rows follow by restricting the reflection character and conjugating. The $H_4$ row at $a=2$ follows from the traceless symmetric square restricted to $\sigma\oplus\sgn_{A_1}\oplus1$. For the three sign rows the harmonic polynomials have respective dimensions $5,25,36$ at the first occurrence of the stated representations. The product of the positive parabolic roots spans the anti-invariants in that degree, by divisibility, and is harmonic by minimal degree.

For the $H_3$ to $H_4$ row at $a=3$, take the standard inclusion on the nodes containing the 5-edge. In the $H_3$ class order of \cite{CHEVIE} the class sizes are
$(1,15,12,15,20,12,12,20,12,1)$. The two input rows followed by the restricted output rows are
\[
\begin{pmatrix}
4&0&-1&0&1&1&-1&-1&1&-4\\
4&0&-1&0&1&-1&-1&1&-1&4\\
16&4&1&0&1&1&1&-1&1&-4\\
16&4&1&0&1&-1&1&1&-1&4
\end{pmatrix}.
\]
The weighted inner product matrix between the two pairs is the identity. The remaining $H_3$ pair at $a=3$ is sign stable and the only two-member family of a proper parabolic is at $a=1$. The remaining $H_4$ family at $a=6$ has size 16, larger than every proper parabolic family. This checks both cuspidal lists.

\subsection{Two closed surface leaves}\label{s:surfaces}

One can detect a missing specialization in rank two or three by using
the quadratic Casimir. The three Hamiltonians above also satisfy
$\{h,e\}=2e$ and $\{h,f\}=-2f$. Suppose a surface leaf contains a grading-fixed
point $x$ with $h(x)\ne0$. Then $de,df$ span its cotangent space on a dense
open set, since $\{e,f\}=h$. The function
\[
                    \Omega=h^2+4ef
\]
Poisson commutes with $e,f$, so is constant on this leaf and its closure.
Its value is $h(x)^2$, since $e,f$ have nonzero weights. Consequently the
closure misses every point leaf.

Take $I_2(2d)$ with $d\ge3$ and parameters $(a,0)$ with $a\ne0$.
Let $D$ be the product of equations of the zero-parameter mirrors. Its
line affords a nontrivial character $\eta$. Each reflection of
nonzero parameter fixes a point of its mirror where $D$ is nonzero,
while across a zero-parameter mirror $D$ has a simple zero, giving sign
$-1$. In $\Delta(1)$ the operators $y_u$ are sums of divided differences
for the nonzero-parameter reflections. Hence they kill $D$, giving a
nonzero map $\Delta(\eta)\to\Delta(1)$. These labels are in a common
block, since degree-zero central elements act by scalars on the two
standard modules and distinguish different grading-fixed points.
Its point is singular and has $h=-da$. It belongs to a surface leaf,
necessarily labelled by the class of a zero-parameter $A_1$. This
is the only possible nontrivial proper label and gives only one leaf,
as the rank-one transverse space has a unique cusp. Thus $\Omega=d^2a^2$
on its closure.

The $d-1$ two-dimensional representations have $h=0$ and form a connected
chain under tensoring by the reflection representation, by the cosine
addition formula on rotations. The four linear characters have nonzero
$h$. Thus the zero block is singular and misses the surface. It is a point
leaf. This proves the assertion about $I_2(6)$ in the introduction;
it uses no existence assertion about rigid modules at $(a,0)$.

For $I_2(m)$ with all parameters nonzero, there is no nontrivial proper
cuspidal label. Again the two-dimensional characters form a chain with
$h=0$, and any linear character at zero joins it on tensoring with the
reflection representation. Thus there is a unique zero block; it is
singular when $m\ge5$. For $m=3,4$ it can be a singleton. The same
uniqueness of the zero block for $m=4$ with one zero parameter follows
from the single two-dimensional character. At zero parameter all labels
are in one block.

Next take $H_3=A_5\times\{\pm1\}$ with $c=-1$. Its reflection
representation $U$ and Galois conjugate $U'$ have $h=5$. On $A_5$,
\[
 U\otimes U'=4+5,\qquad \Sym^2 U=1+5,\qquad \bigwedge^2 U=3,
\]
where the numbers denote characters by degree and $3$ is the restriction
of $U$. Central inversion acts negatively on $U,U'$. Thus $U'$ occurs
in $\Sym^2U\otimes U$ and does not occur in $\bigwedge^2U\otimes U$.
Equivalently there is an Adams edge of degree two. The corresponding
singular point must be on the unique surface leaf, labelled by $I_2(5)$,
the only proper nontrivial parabolic with a cusp. On its closure $\Omega=25$.
The two four-dimensional characters are the only labels with $h=0$.
They are joined by a degree-one edge since $3\otimes4$ contains $4$
on $A_5$ and tensoring by $U$ changes central parity. Their block
is singular, so is the point leaf. Thus label containment also fails to
imply specialization for nonzero equal parameters.

\subsection{Type \texorpdfstring{$F_4$}{F4} and the classification of cusps}\label{sec:f4cusps}

For the two reflection classes of $F_4$ write $a,b$ for the long and
short parameters respectively. Up to independent sign changes, a diagram
automorphism and common rescaling, the following list gives the zero
blocks at all nonzero parameter vectors. The last column allows the
trivial parabolic.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Euler-zero blocks and proper sources in $F_4$.}\label{tab:f4}
\smallskip
$\displaystyle
\begin{array}{ccc}
\toprule
(a,b)& \text{size of the zero block}&\text{proper cuspidal sizes}\\
\midrule
(1,1)&11&1,3\\
(0,1)&9&1,2,3\\
ab\ne0,\ a\ne\pm b&5&1\quad
  (\text{also }4\text{ if }b/a\in\{\pm2,\pm1/2\})\\
\bottomrule
\end{array}
$
\end{minipage}\end{center}
Each class has 12 reflections, and
the two character values on them have the same absolute value whenever
both are nonzero. In the ordinary character order of \cite{CHEVIE},
the five characters with both traces zero are linked by the degree-one
edges $25$--$j$, $j=9,14,15,16$. At equal weight add the chains
$25$--$11$--$18$--$2$, $14$--$19$--$3$ and the edge $19$--$12$.
For $a=0$ add $16$--$21$--$5$ and $16$--$22$--$6$.
These edges have multiplicity one and exhaust the zero labels in each case.

To check the last column, in $B_n$ denote the transposition parameter by
$\kappa$ and the sign-change parameter by $c_1$. If $\kappa\ne0$, a cusp
requires $c_1=\pm m\kappa$, $m\in\mathbb Z_{\ge0}$, $n=k(k+m)$, $k\ge1$;
the family has $\binom{2k+m}k$ labels \cite[\S6]{BT}. For two nonzero
parameters this leaves just $B_2$ at $m=1$ and $B_3$ at $m=2$.
If one parameter vanishes, neither $B_2$ nor $B_3$ has a cusp: $m=0$
would require square rank, and for $\kappa=0\ne c_1$ a symmetric power
of a smooth symplectic surface has no point leaf. Only the zero nodes
of types $A_1,A_2$ remain. This proves that each of the three zero
blocks is cuspidal.

On the Lusztig side take real weights $0\le a\le b$, $b>0$.
For a character $A$ let $p(A)$ be the
largest $\mathbf a$-value among constituents of restrictions to proper
standard parabolics. Starting at zero for the trivial group use
\cite[Def.~4.1 and Rem.~4.3]{GeF}
\[
 \mathbf a_A=\max\{p(A),p(A\otimes\sgn)-\omega(A)\},
 \qquad \omega(A)=\sum_s c_s\chi_A(s)/\dim A.
\]
Compute restriction multiplicities by the ordinary inner product.
Concretely, the signed cycle types on the long and short root lines
together distinguish the 25 conjugacy classes. For each standard
parabolic read the class of each element from these two types.
The factors of type $A$ use the symmetric group characters. For a signed
permutation with underlying permutation $\sigma$, the row indexed by
$(\lambda,\mu)$ is the sum over $\sigma$-stable subsets of size $|\mu|$
of the product of the signs on the subset and the Specht characters of
shapes $\mu,\lambda$ on the subset and complement, respectively.

Each maximum is a maximum of integral linear forms. Discard forms dominated
coefficientwise by another. For $a>0$ take $r=b/a\ge1$, and collect $1$
and the intersections of distinct lines within a maximum or between
maxima for a source and target with nonzero branching multiplicity.
Keeping even intersections at which neither line realizes the maximum
gives the following twenty values in increasing order:
\[
\begin{gathered}
 1,\ \tfrac87,\ \tfrac76,\ \tfrac{11}9,\ \tfrac54,\ \tfrac43,\
 \tfrac{10}7,\ \tfrac32,\ \tfrac{11}7,\ \tfrac85,\\
 \tfrac53,\ \tfrac74,\ 2,\ \tfrac73,\ \tfrac52,\ 3,\ \tfrac72,\
 4,\ 5,\ 10 .
\end{gathered}
\]
The equalities of $\mathbf a$-values deciding truncation are constant
on each complementary interval. It therefore suffices to take the
twenty values themselves, the nineteen intervening midpoints, a point
of the final ray and $a=0$. These are 41 tests. At each test merge the
supports of the truncated images of each source family, and their sign
twists, proceeding upwards in rank. This gives precisely the families:
members connected by a constructible character have their nonempty
images connected by its truncation, and all constructible characters
arise by these operations. For cuspidality check for every source family
whether the images are distinct irreducibles of multiplicity one filling
the target family or its sign twist. The only families left have respectively
$11,9,5$ members in the three rows above, with exactly the labels on the
displayed trees. This also checks the boundary $b=2a$ where a proper
parabolic contributes a four-member family.

\begin{cor}\label{zero}
In exceptional irreducible Coxeter type and in type $I_2(m)$, $m\ge5$,
at a parameter vector not identically zero, exactly one singular
grading-fixed point has Euler value zero. It is the unique cuspidal point.
\end{cor}
\begin{proof}
The bracket $\{e,f\}=h$ from Section~\ref{sec:cusps} forces every
cuspidal point to have Euler value zero. At a nonzero parameter it
therefore suffices to identify the singular zero blocks and show that
none lies on a positive-dimensional leaf.

For $H_3$ the two degree-four labels in Section~\ref{s:surfaces}
give the only zero block. The only possible proper singular label
is $I_2(5)$, whose surface has nonzero Casimir. For $I_2(m)$ with
all parameters nonzero the chain of two-dimensional labels in the
same section exhausts the zero block after adjoining the linear
labels at zero. It has at least two members, and no proper
nontrivial parabolic has a cusp. With one zero parameter, $m=2d$
and $d\ge3$. The same chain is the entire zero block, while the
only possible surface has $\Omega=d^2a^2\ne0$.

In $F_4$, Table~\ref{tab:f4} and the paths of Section~\ref{sec:f4cusps}
give a single zero block of size $11$, $9$ or $5$. Its size excludes
every proper source in the corresponding row. In $H_4$ and
$E_6,E_7,E_8$, the components of Table~\ref{tab:components} give the
zero families in Table~\ref{tab:sizes}. Their nonsingleton sizes are
$16,5,2,17$, respectively. None occurs among the proper sources
for that type. The extra zero block in $E_8$ is a singleton and hence
smooth. In each case the nonsingleton block is singular by
\cite[Thm.~1.4]{BT}, so the only remaining leaf is the point itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{coxresult}]
Section~\ref{sec:cox} gives the family comparison, completed by
Table~\ref{tab:components}. For the cuspidal comparison,
Corollary~\ref{zero} identifies the unique CM cusp at nonzero
parameter in each type it covers. Table~\ref{tab:hcusps} for $H_3,H_4$,
the truncated inductions of Section~\ref{sec:f4cusps} for $F_4$,
and \cite[Thm.~4.5]{Ciu} for the $E$ types identify the same
families on the Lusztig side.

For classical groups use \cite[Thm.~A and \S\S5--7]{BT}, with the
description of the $D_n$ leaves in \cite[\S9.D]{Auto}. The condition on
the two parameters of $B_n$ above also shows uniqueness for complex
parameters, since a nonzero pair allowing a cusp is proportional to
a real one. At all-zero parameters use \cite[Lemma 4.11]{BT} and the
origin of the linear quotient. Together with the dihedral comparison
of \cite[Thm.~A]{BT}, the preceding tables and the product argument
prove the assertion on cuspidal families in Theorem~\ref{coxresult}.
The leaves with a given label are parametrized by normalizer orbits on
the cuspidal points of the parabolic \cite[Thm.~4.13]{BT}. We just
proved that there is at most one such point, which proves the last
assertion.
\end{proof}

\subsection{A missing incidence in type \texorpdfstring{$E_7$}{E7}}

The preprint of \cite[\S4.9]{Bel} states equality of the orders without a proof. The later \cite[Thm.~3.4(b)]{BT} gives necessity and asks for the converse in Conjecture D(b). We use the parabolic local equivalence of \cite[\S5.5]{Bel}, which uses the leaf label and does not require this converse.

\begin{lemma}[Support of an omitted type]\label{omit}
For a set of labels $S\subset\Irr(W)$ let $p_S$ be the sum of their central primitive idempotents in $\C W$. The points $x\in X_c(W)$ admitting a nonzero $H_x$-module omitting every type in $S$ form a closed subset.
\end{lemma}
\begin{proof}
Take the support over $Z(H)$ of the finite module $H/Hp_SH$. Its fibre is the corresponding quotient of $H_x$, which is nonzero precisely when such a module exists. The assertion follows by Nakayama's lemma.
\end{proof}

\begin{prop}For $W(E_7)$ at a nonzero equal parameter the point leaf is outside the closure of the leaf labelled by $W(E_6)$.\end{prop}
\begin{proof}
Let $P=W(E_6)\subset W=W(E_7)$ be a standard maximal parabolic. The nonzero equal parameter on $P$ has a rigid module with underlying $P$-type $10_s$, by \cite[Thm.~3.5]{Ciu}. Its central point is cuspidal by \cite[Thm.~C]{BT}. By \cite[Thm.~7.1]{Bon} there is a two-dimensional leaf $\mathcal L$ with label $P$. The cuspidal point of $P$ is unique. Bellamy's equivalence and its compatibility with restriction to $W$ \cite[\S5.5, theorem and following proposition]{Bel} imply that at every $x\in\mathcal L$ there is a module of $W$-character $\Ind_P^W10_s$.

Now $[W:P]=56$. The central involution $-1$ of $W$ lies in no conjugate of $P$, as $P$ fixes a nonzero vector. Its trace on this induced character is zero. Thus the two eigenspace dimensions are
\[
                        280,\qquad 280 .
\]
Each irreducible $W$-character has a single parity for this involution. In particular neither character of degree 512 occurs. Apply Lemma~\ref{omit} with
$S=\{\phi_{512,11},\phi_{512,12}\}$. The closed support contains $\overline{\mathcal L}$.

At the point leaf of $W$ those two labels are the entire family. Every simple at that point is the head of a baby Verma module with one of these generating types. That type survives in the head because it generates. Every nonzero module over this finite-dimensional central reduction thus contains a type in $S$ upon restriction to $W$. The point is outside the closed support. Its parabolic is $W$, which contains $P$. This disproves \cite[Conj.~D(b)]{BT}.
\end{proof}

In fact $\mathcal L$ is closed. The boundary of a leaf is a union of smaller leaves, and the unique zero-dimensional leaf has just been excluded. The module induced along the leaf supplies a closed condition on all its possible specializations.

The order counterexample can be read separately from the eighth-moment calculation. For $E_6$ use \cite[Thm.~4.6]{Ciu}. For $E_7$, the two possible labels in \cite[Rem.~4.7]{Ciu} are linked by a single tensor product with $U$: $\langle\chi_{\phi_{512,12}},\chi_{\phi_{512,11}}\chi_U\rangle=2$. They exhaust the zero Euler labels. The size argument above then gives cuspidality. No $E_8$ data are needed.
\section{Normalization of leaf closures}\label{sec:normalization}
Let $V$ be the complexification of the real geometric representation of a finite Coxeter group $W$. Fix an invariant Euclidean form, extended bilinearly, and identify vectors and covectors. Use the usual geometric normalization so that diagram automorphisms are orthogonal. Choose normals $a_s$ to reflection hyperplanes with $(a_s,a_s)=2$. Write $x_u$ for the function $b\mapsto(u,b)$ and $y_u$ for the second set of generators. The mixed relation in the rational Cherednik algebra is
\[
 [y_u,x_v]=t(u,v)-\sum_{s\in\Refls(W)}c_s (u,a_s)(v,a_s)s,
\]
with the same parameter $c$ as in Section~\ref{sec:algebra}, since now $\epsilon_s=-1$ and the two normals pair to $2$. Write $X=X_c(W)$. We use the Poisson Dunkl localization and normality of $X$ \cite{BR,EG,Bon}. The grading gives weights $1,-1$ to $x,y$.

Let $\tau$ be a diagram automorphism fixing $c$, including the identity. Use the reduced fixed variety $X^\tau$ with the bracket defined on invariant lifts \cite[\S2.C]{Auto}. For a parabolic $P$ which is the stabilizer of a vector of $V^\tau$, set
\[
 B=V^P,\quad D=B^\perp,\quad F=B^\tau,\quad
 U=\{b\in F: W_b=P\},\quad \Gamma=(N_W(P)/P)^\tau .
\]
Here $W_b$ denotes the stabilizer of $b$. Let $W_\tau=W^\tau$ act on $V^\tau$, and set $P_\tau=P^\tau$. The group $\Gamma$ is precisely the relative group $N_{W_\tau}(P_\tau)/P_\tau$ of \cite[Lemma 3.11]{Auto}. It acts faithfully and orthogonally on $F$. We give the chamber argument below. For $P=1$ the transverse space is a point.

\begin{theorem}\label{normprecise}
Let $L$ be the leaf of $X^\tau$ attached to $(P,q)$, with $q$ a point leaf of $X_{c|P}(P,D)^\tau$. There is a grading-equivariant Poisson isomorphism
\[
                    (\overline L)^{\rm nor}\simeq X_d(\Gamma,F).
\]
For each reflecting hyperplane $H$ of $\Gamma$, let $r_H$ denote its reflection. One can take
\begin{equation}\label{coeff}
 d_{r_H}^2=\sum_{\substack{s\in\Refls(W)\setminus P\\ F\cap a_s^\perp=H}}
                 c_s^2\frac{(a_s,a_s)}{(\pr_F a_s,\pr_F a_s)}.
\end{equation}
The square roots may be chosen independently on the orbits of hyperplanes. All projections in the denominators are nonzero real vectors. All closures are reduced.
\end{theorem}

This is Conjecture B of \cite{Auto} in the indicated range. It includes every untwisted finite Coxeter group. Nonorthogonal twists and general complex reflection groups are not covered. In a relative group one may use the rational Cherednik algebra for a finite linear group, allowing a group not generated by reflections, as in \cite[\S1]{Auto}. The elementary properties used for such groups also follow by taking invariants of the reflection-subgroup centre under the finite residual group (the other coset terms of a central element vanish after Dunkl localization). The two quadratic Hamiltonians are invariant under the residual group.

For comparison, \cite[\S9]{Auto} treats classical families including the type $D$ diagram involution. Bellamy, Maksimau and Schedler \cite[Thm.~1.1]{BMS} identify the normalizations for wreath products using quiver varieties. That result overlaps the untwisted $B_n$ case and also goes beyond the real reflection setting. Our argument uses the real orthogonal structure and includes exceptional groups, including their parameter-preserving diagram actions.

\paragraph{Two projections.}
First we use an algebraic base change over the locus where no reflection outside $P$ fixes the base vector. This gives the cotangent chart and fixes its momentum coordinate. Next we determine both quadratic Hamiltonians on this same chart. A priori their poles could come from more hyperplanes than the relative reflections. The key exclusion is Lemma~\ref{pole}. Finally the Fourier element supplies a second chart. Both charts are needed since the complement of the first one can be a divisor.

\subsection{A parabolic chart with a specified momentum}

Here $P$ is any parabolic. Set
\[
 D_0=\prod_{s\notin P} x_{a_s}^2,\qquad
 V^\circ=\{D_0\ne0\},\qquad A=\C[V]^W,\quad R=\C[V^\circ]^P ,
\]
where products and sums indexed by $s$ only run over reflections. Every stabilizer in $W$ of a vector in $V^\circ$ is contained in $P$, by the reflection stabilizer theorem. Thus $V^\circ/P\to V/W$ is \'etale. The two completed local rings at a closed vector are the invariants of the same completed ring under its identical stabilizers.

\begin{lemma}\label{chart}
There is a Poisson isomorphism over $V^\circ/P$
\[
  X\times_{V/W} V^\circ/P
           \ \simeq\ X_{c|P}(P,V)|_{V^\circ/P}.
\]
It is compatible with the grading, the normalizer, and orthogonal diagram symmetries preserving $P,c$. On the right the space before restriction is $T^*B\times X_{c|P}(P,D)$. In cotangent coordinates $(b,p)$ on the locus with stabilizer exactly $P$, the second variable is the free $B$-momentum in this product.
\end{lemma}

\begin{proof}
Write $\underline H_t=H_{t,c|P}(P,V)$, with the $P$-fixed directions included. We work over $\C[t]$ before setting $t=0$. The localization $\underline H_t[D_0^{-1}]$ has the localized PBW form since $D_0$ is $P$-invariant and $[y_u,D_0]=t\partial_u D_0$. Use the free right module of functions $g:W\to\underline H_t[D_0^{-1}]$ with $g(p'w)=p'g(w)$ for $p'\in P$. A homomorphism from $H_{t,c}(W,V)$ to its endomorphisms is given by
\begin{align}
 (\Theta(v)g)(w)&=g(wv) &&(v\in W),\notag\\
 (\Theta(x_u)g)(w)&=x_{wu}g(w),\notag\\
 (\Theta(y_u)g)(w)&=\underline y_{wu}g(w)+
  \sum_{s\notin P}c_s\frac{(wu,a_s)}{x_{a_s}}g(sw).\label{matrix}
\end{align}
For verification, invert all root functions and use the Dunkl convention of \cite[\S3.1.G]{BR},
\[
                 y_u\longmapsto p_u+\sum_s c_s\frac{(u,a_s)}{x_{a_s}}s,
 \qquad [p_u,x_v]=t(u,v).
\]
The differential or Rees Weyl algebra on the complement acts diagonally with entry $w$ applied to the operator in position $w$. Group elements act by right translation of the argument. Regrouping the terms for reflections in $P$ gives \eqref{matrix}. PBW makes the further localization injective, so the formula holds already with only $D_0$ inverted. The convention with $s-1$ would change the momentum by a logarithmic one-form.

At $t=0$ the formula gives
\[
 R\otimes_A H_{0,c}(W,V)
             \ \simeq\ \Mat_{[W:P]}\big(\underline H_0[D_0^{-1}]\big).
\]
To see this, first
\[
        R\otimes_A\C[V]\longrightarrow
               \prod_{P\backslash W}\C[V^\circ],\qquad
        r\otimes h\longmapsto (r\,w(h))_{w}
\]
is an isomorphism after choosing representatives. Each projection is onto since $D_0^{-1}\in R$. Distinct closed images are disjoint: equality of two pairs $([z]_P,w^{-1}z)$ and $([z']_P,v^{-1}z')$ implies $z'=p'z$ and $p'^{-1}vw^{-1}\in W_z\subset P$. The Chinese remainder theorem gives surjectivity, and both modules are free of rank $|W|$ over $R$ by the reflection invariant theorem. Now filter by $y$-order. In the associated graded, the $y$'s act diagonally in the transformed bases. The diagonal idempotents, group translations and the $P$-corner give all matrix entries in the graded skew polynomial algebra. Injectivity follows degree by degree from equal finite ranks over $R$, or from the full Dunkl localization.

Centres commute with this flat base change, being kernels of the commutators with finitely many generators. The map from the original centre is Poisson since \eqref{matrix} lifts over $t$, and the bracket extends uniquely under \'etale base change. The formulas are equivariant. For instance $n\in N_W(P)$ acts on functions by applying $n$ to the coefficients of $g(n^{-1}w)$, which commutes with the original $W$-algebra action. A diagram symmetry acts by simultaneous conjugation on the group indices and by its given action on the coefficients. The product description follows by orthogonal splitting.
\end{proof}

\subsection{The open part of a leaf}

We give the descent details since replacing a stabilizer by a whole relative group without checking its action could change the function field. The cotangent symplectic form is normalized by $\{p_u,x_v\}=(u,v)$.

\begin{lemma}\label{dense}
The open part of $L$ above the stratum $U/\Gamma$ is
\begin{equation}\label{open}
                 (U\times F^*)/\Gamma_q,\qquad \Gamma_q=\Stab_\Gamma(q).
\end{equation}
The chart is Poisson with the cotangent structure. Its first projection is induced by $U\to V/W$. Both projections of $\overline L$ to $V/W$ and $V^*/W$ have image the image of $F$ (identifying the two bases).
\end{lemma}
\begin{proof}
A diagram automorphism fixes a regular real vector in the fundamental chamber. Hence it is full: at this vector the quotient is \'etale, and $(V/W)^\tau$ is an affine space by choosing homogeneous invariant generators in a $\tau$-stable complement to decomposables. The dimension of this fixed space is therefore $\dim V^\tau$. No $w\tau$-fixed space can have higher dimension, by finiteness of the quotient map. By \cite[Thm.~3.4, Lemma 3.11]{Auto} we have $V^\tau/W_\tau=(V/W)^\tau$ and the relative group in the statement. Here $W_\tau=W^\tau$: the pointwise stabilizer of $V^\tau$ is trivial, so its setwise stabilizer commutes with $\tau$. For $b\in U$ its stabilizer in $W^\tau$ is $P_\tau=P^\tau$. The fixed space of $P_\tau$ in $V^\tau$ is $F$ by \cite[(3.8)]{Auto}. Thus the stratum is $U/\Gamma$ and $U$ is a free $\Gamma$-cover of it. One may also see the normalizer identity by representing any $\tau$-fixed coset in $N_W(P)/P$ by the unique element preserving the positive system of $P$. This representative commutes with $\tau$.

For detail on this stratum description, if a reflection hyperplane of $W$ through $b'\in F$ contains $F$, its reflection fixes $U$ and hence lies in $P$. If it does not contain $F$, its restriction to $V^\tau$ is a mirror of $W_\tau$ by \cite[Thm.~3.4(c)]{Auto}. Thus $U$ is the exact-stabilizer locus in $F$ for the folded action as well. The orbit-type stratum in the finite quotient is the indicated quotient of $U$: locally in completed rings at each vector, restrict the invariants of the stabilizer to its fixed subspace, where every power series extends invariantly by a linear projection. The same argument without folding applies to ordinary strata.

An equivariant \'etale map gives an \'etale map on reduced fixed loci at fixed points. This follows by the equivariant isomorphisms of completed local rings there, passing to the fixed subschemes and then reducing. It is Poisson here by invariant lifts. Thus Lemma~\ref{chart} near a chosen lift $b\in U$ gives the fixed product with factors $T^*F$ and $X_{c|P}(P,D)^\tau$. Above $b$ the base coordinate of the transverse factor is zero. This computation is in the ambient \'etale chart before taking that fibre. In particular the Poisson rank at such a point is
\[
             2\dim F+\rk_{\mathrm{Pois}}(\text{transverse point}).
\]
The whole inverse image of a base stratum need not be a Poisson subvariety.

The labels can be identified on this chart. The Hamiltonians
\[
          e=\tfrac12\sum x_i^2,\qquad f=-\tfrac12\sum y_i^2,\qquad
          h=\tfrac12\sum(x_i y_i+y_i x_i)
\]
integrate to the linear $\SL$ action on the two sets of generators \cite[Remark 3.6.4]{BR}. They commute with $\tau$ in the sense that the three functions are invariant. The action preserves every leaf and includes the Fourier element interchanging the two projections up to sign. These assertions follow also from $[e,y_i]=-t x_i$, $[f,x_i]=-t y_i$ with $t$ restored and the definition of the fixed-locus bracket. The fixed variety has finitely many algebraic leaves by \cite[\S4]{Auto}.

Choose the base stratum meeting the first projection of a leaf densely. Put $r=\dim F$. Both projected closures have dimension at most $r$ by Fourier symmetry, so finiteness of the double projection gives $\dim L\le2r$. The rank formula gives the reverse inequality and forces a transverse point leaf. Such points are grading fixed and project to zero in both transverse bases.

Conversely, for each such $q$, the connected symplectic slice $U\times F^*\times\{q\}$ in the product chart maps into one leaf of dimension $2r$, its image open there. It is the product leaf locally, and the \'etale map is locally a Poisson isomorphism in the analytic topology. The constructible image is Zariski open in that leaf (or restrict the \'etale map to the smooth leaf).

The projection contains the stratum, so its closure is exactly the image of $F$. The image of the complement of $U$ in $F$ is closed and disjoint from the stratum. Applying the Fourier element gives the second assertion for projected closures.

The projections of the affine closure themselves contain the whole image of $F$ in each base. The double projection is finite, so its image is closed and has dimension $2r$. It therefore fills the product of the two irreducible projected closures.

The pullback above $U$ is a union of the indicated slices with point labels in a single $\Gamma$-orbit. Distinct orbits would give disjoint nonempty open subsets of the irreducible leaf. The slices are disjoint and identified only by normalizer action by Lemma~\ref{chart}. Descent gives \eqref{open}. Equivalently, the resulting map from \eqref{open} to the open leaf is a bijective \'etale morphism, by the product charts. This identifies the labels in the parabolic description of \cite[\S8]{Auto} directly in the present setting.
\end{proof}

\subsection{Restriction of the quadratic Hamiltonians}

\begin{prop}\label{ham}
On the chart \eqref{open} the functions $e,f$ are
\begin{equation}\label{potential}
 e=\frac{(b,b)}{2},\qquad
 f=-\frac{(p,p)}{2}+
       \frac12\sum_{s\notin P}c_s^2\,\frac{(a_s,a_s)}{(a_s,b)^2}.
\end{equation}
\end{prop}
\begin{proof}
For $e$ the assertion follows by restriction. For $f$ work at $t=0$ with the actual matrix \eqref{matrix}. Compute the entry from the identity coset back to itself. The diagonal-diagonal term gives the quadratic Hamiltonian of the parabolic product. Its transverse contribution vanishes at $q$ by its nonzero torus weight. A single off-diagonal step cannot contribute. Two off-diagonal steps labelled by $s,s'\notin P$ contribute only if $s's\in P$. Then $sb=s'b$ for $b\in U$. Since two distinct real reflections move $b$ nontrivially in distinct lines, we must have $s=s'$. In that case the coefficient in the square of the $i$th generator is
\[
 c_s^2\frac{(u_i,a_s)(su_i,a_s)}{x_{a_s}^2}
       =-c_s^2\frac{(u_i,a_s)^2}{x_{a_s}^2}
\]
in an orthonormal basis $(u_i)$. The denominators are invertible in the chart. At $t=0$ the diagonal free momentum commutes with these denominators, and no mixed diagonal term is a returning path. Sum over $i$ and all $s\notin P$ and multiply by $-1/2$. The sum over $s$ is $P$-invariant, so it can be evaluated as a base function even though individual denominators need not be central. Since $f$ is central, this diagonal entry is the scalar central image. Evaluation on the fixed slice gives \eqref{potential}.
\end{proof}

\paragraph{The hyperplanes.}
The complement of $U$ in $F$ is the union of the hyperplanes $F\cap a_s^\perp$ for $s\notin P$ by the reflection stabilizer theorem. Each reflecting hyperplane of $\Gamma$ occurs in this list since $\Gamma$ acts freely on $U$. The converse is not needed. For any distinct hyperplane $H$ on this list let $u$ be its signed orthonormal normal coordinate on $F$. The sum of all terms at $H$ in $f$ is $g_H/(2u^2)$ with $g_H$ given by the right side of \eqref{coeff}. Coefficients are constant on $\Gamma$-orbits.

\begin{lemma}[Poles require reflections]\label{pole}
If $H$ is not a reflecting hyperplane of $\Gamma_q$, then $g_H=0$.
\end{lemma}
\begin{proof}
Let $Y=(\overline L)^{\rm nor}$. Every $I\in\C[F]^{\Gamma_q}$, viewed on the open chart, extends regularly to $Y$. It is integral over the image of $\C[V]^W$ because $F\to V/W$ is finite. The action of $\SL$ on $\overline L$ lifts algebraically to $Y$ by normalization, using normality of $\SL\times Y$. Therefore the derivation induced by $-f$ is locally nilpotent on $\C[Y]$: it differentiates a root subgroup. On the chart this is precisely the cotangent Hamiltonian derivation.

At a general point of $H$ the stabilizer in $\Gamma_q$ is trivial. A nontrivial real orthogonal transformation fixing $H$ pointwise would be its reflection. The quotient is \'etale there, so some invariant polynomial $I$ has nonzero normal derivative along $H$. Take normal and tangential coordinates $(u,z)$ with momenta $(v,w)$ and write
\[
        -f=\tfrac12(v^2+(w,w))+a/u^2+R(u,z),\qquad a=-g_H/2 ,
\]
where $R$ is regular at the generic point of $u=0$. Expand over $\C(z)$ in Laurent series in $u$ with polynomial momentum variables. Give $u,v,z,w$ weights $1,-1,0,0$ respectively. For $D_f=\{-f,-\}$ the component of lowest possible degree is
\[
                 D_{-2}=v\partial_u+2a u^{-3}\partial_v .
\]
All other components have degree at least zero, and $D_{-2}$ kills the term $I(0,z)$ of weight zero. Hence for $n\ge1$ the component of weight $1-2n$ in $D_f^n I$ is exactly
\[
                      I_u(0,z)D_{-2}^{\,n}u.
\]
Any use of a remainder operator costs at least two weight units. Each finite iterate has bounded momentum degree, so this coefficient is well defined. If $a\ne0$, choose $r^2=-2a$. The substitution $v=r/u$ is compatible with $D_{-2}$ and yields
\[
       D_{-2}^{\,n}u\big|_{v=r/u}
          =r^n\prod_{j=0}^{n-1}(1-2j)\,u^{1-2n}\ne0 .
\]
This contradicts local nilpotence on $I$. Thus $a=0$.
\end{proof}

\subsection{Recovering the full relative group}

\begin{lemma}\label{stabilizer}
The relative group fixes $q$. In particular $\Gamma_q=\Gamma$ in \eqref{open}.
\end{lemma}
\begin{proof}
First let $W$ be irreducible. For $F=0$ the group is trivial. For a common nonzero parameter, each $g_H$ is a strictly positive real multiple of $c^2$, since the normals and fixed spaces are real. By Lemma~\ref{pole} every wall of $U$ is a mirror of $\Gamma_q$. In particular $\Gamma_q$ acts transitively on the chambers of the real complement. Reflections in adjacent walls give the adjacent chambers, and a generic segment crosses only one wall at a time.

The arrangement is preserved by $\Gamma$. An element of $\Gamma$ stabilizing a chamber fixes a point of that chamber by averaging, and so is the identity by freeness on $U$. Consequently $\Gamma_q=\Gamma$.

At $c=0$ the only possible transverse point leaf is the origin. Simultaneous dilation of the linear quotient preserves the finite set of point leaves of its fixed locus, and only the origin is fixed by all dilations.

It remains to consider two distinct parameters. The only irreducible types with two reflection classes are $B_n,F_4,I_2(2m)$. A nontrivial diagram automorphism in these types, when present, exchanges the classes, so $\tau=1$. For a proper standard $P$, there is at most one component not of type $A$, as it must use the unique multiple edge. Each type $A$ component has at most one ordinary point leaf, by smoothness at nonzero parameter and the zero-parameter description \cite[\S5]{BT}.

Normalizer elements can be represented by elements preserving the positive system of $P$, so they act on transverse factors by diagram actions and permutations. The only possible non-$A$ component is $B_j$. Its diagram has no symmetry for $j>2$, and for $j=2$ the exchange would conjugate two reflections of distinct $W$-classes. Hence the normalizer fixes the tuple of point labels. The cases $P=W,1$ are immediate.

Finally, for general $W$ choose a standard $\tau$-stable $P$ by moving a real vector in $U$ to the closed fundamental chamber. The shortest element doing so commutes with $\tau$ by uniqueness.

Split the diagram into cycles of irreducible components permuted by $\tau$. On a cycle of length $m$ the relative fixed group identifies by first projection with $(N_{W_1}(P_1)/P_1)^\sigma$, where $\sigma=\tau^m$ on the first component. The transverse fixed variety identifies with the $\sigma$-fixed variety in that factor, with its bracket divided by $m$.

A function there is lifted by a $\sigma$-invariant lift in the first factor and averaged across the $m$ factors. Cross brackets vanish and the sum of the $m$ equal terms gives the stated factor. This scaling does not change point leaves. The action is precisely that of the identified relative group, so the irreducible case on each cycle proves the assertion.
\end{proof}

This argument uses only the point-leaf statement for type $A$ from the classification. In particular it does not depend on the computational verification of exceptional characters.

\subsection{Two charts suffice}

\begin{proof}[Proof of Theorem~\ref{normprecise}]
There is nothing to prove for $F=0$. Let $Y' = X_d(\Gamma,F)$ with the parameters in \eqref{coeff}. Over $U/\Gamma$ the ordinary Dunkl chart of $Y'$ is $(U\times F^*)/\Gamma$. Indeed $U$ avoids all reflection hyperplanes and the action is free. In the case of a finite group larger than its reflection subgroup one can first localize for the reflection subgroup and then take residual invariants. The formula for $e$ there is $(b,b)/2$. The same two-step computation as in Proposition~\ref{ham}, with trivial parabolic, gives
\[
             f=-\tfrac12(p,p)+\sum_{H\ \mathrm{mirror\ of}\ \Gamma}
                               \frac{d_{r_H}^2}{2u_H^2}.
\]
By Lemma~\ref{pole} the two Hamiltonians on $Y'$ match those on $Y$ exactly. By Lemmas~\ref{dense} and \ref{stabilizer} we have an isomorphism between dense open charts in the two normal affine varieties. On the $Y$ side, no extra points of the closure appear above $U/\Gamma$: any such boundary point would lie on a smaller leaf, whereas the \'etale product forces Poisson rank at least $2\dim F$. Normalization is an isomorphism over the smooth leaf.

The resulting birational map intertwines the rational $\SL$ actions. Indeed it intertwines the infinitesimal generators from $e$ and $f$ by the Poisson equality. For either additive root subgroup the Taylor coefficients of the action on rational functions at the identity are the successive derivations divided by factorials. A rational function over the function field regular at the identity is determined by this expansion. The two root subgroups generate $\SL$. Thus the birational map agrees with its translate by the Fourier element, and the chart isomorphism extends to the union with its Fourier translate, on both sides. On overlaps the morphisms agree by density and separatedness.

Put $r=\dim F$. The first chart on $Y$ omits only points above the image of $F\setminus U$ in the first base, of dimension at most $r-1$. The translated chart has the corresponding property in the second base. The double projection on $Y$ is finite, as a composition of normalization, closed inclusion and the original finite map. Hence the complement of the union has dimension at most $2r-2$. The same argument holds on $Y'$ with base $F/\Gamma$. Normal affine varieties are recovered from regular functions on opens with complement of codimension at least two. Extending the two pullbacks gives inverse isomorphisms.
Transport the Poisson bracket of $Y'$ to $Y$ along this isomorphism.
For any two functions on the leaf closure, the bracket of their
pullbacks and the pullback of their bracket agree on the first chart.
Both are regular on $Y$, hence agree everywhere. Thus the normalization
map is Poisson. Grading equivariance follows by the same density
argument applied to the dilation action.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{normintro}]
For a leaf of the reduced fixed variety, Lemma~\ref{dense} gives its
parabolic label and transverse point. Lemma~\ref{stabilizer} identifies
the stabilizer of that point with the entire relative group.
Theorem~\ref{normprecise} now gives the stated isomorphism, with
parameters determined by \eqref{coeff}.
\end{proof}

\section{The closure order and the fibres of normalization}\label{sec:closure}

We return to the untwisted case. Write $\nu_P$ for the normalization of
$\overline{L_P}$ followed by its closed embedding into $X_c(W)$.
A parabolic is called \emph{occurring} if the Calogero--Moser space
on its essential representation has a point leaf. We always include
the trivial subgroup. This condition depends only on the conjugacy
class of the parabolic, and Theorem~\ref{coxresult} makes $L_P$ unambiguous.

\begin{theorem}\label{incidence}
Suppose $P,Q$ occur. For each $R\subseteq Q$ conjugate to $P$ in $W$ write
\[
 Q=\prod_i Q_i,\qquad R_i=R\cap Q_i,\qquad R=\prod_i R_i,\qquad c_i=c|_{Q_i},
\]
where $Q_i$ are irreducible. Count the $Q$-conjugacy classes of such $R$
which satisfy at least one of the following conditions in \emph{each}
factor, writing $G=Q_i$, $S=R_i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S=1$, $S=G$, $c_i=0$, or $G$ has classical type $A,B,D$.
\item $\rk G-\rk S$ is even.
\item $G=F_4$ with exactly one parameter zero, and $S$ is generated
by a reflection of that class.
\end{enumerate}
Denote the count by $N(P,Q)$. For every $x\in L_Q$ we have
\[
 \#\nu_P^{-1}(x)(\C)=N(P,Q),\qquad
 L_Q\subseteq\overline{L_P}\quad\Longleftrightarrow\quad N(P,Q)>0.
\]
Here the fibre is counted by geometric points, without scheme multiplicities.

Equivalently, for each pair $S\subseteq G$, write $F$ for the fixed
space of $S$ in the essential representation of $G$ and
$\Gamma=N_G(S)/S$. With relative parameters $d_r$ given by \eqref{coeff},
the test is the existence of some $\chi\in\Irr\Gamma$ with
\begin{equation}\label{test}
                 \sum_{r\in\Refls(\Gamma)}d_r\chi(r)=0.
\end{equation}
\end{theorem}

A single Euler test for the product would give an incorrect criterion.
For two copies of $I_2(5)\subset H_3$ at the same nonzero parameter, the
opposite choices of character on the relative lines make the two nonzero
Euler values cancel. Neither of the two surface closures contains a cusp.

\subsection{Reduction to irreducible transverse spaces}\label{sec:reduce}

Put $B=V^Q$ and $D=B^\perp$. By Lemma~\ref{chart} there is an \'etale
Poisson map
\[
 \pi:\mathcal O\subset T^*B\times X_{c|Q}(Q,D)\longrightarrow X_c(W).
\]
The open condition is that the base vector in $V$ have stabilizer
contained in $Q$. Take $b$ with $W_b=Q$, a covector $p\in B^*$ and the
cuspidal point $q$ of $Q$. Then $\xi=(b,p,q)$ lies in the chart and
$\pi(\xi)\in L_Q$. Denote by $M_R$ the leaf labelled by $R$ in the
transverse space. A parabolic of $Q$ is a parabolic of $W$: perturb
$b$ by a general small multiple of a vector with prescribed
$Q$-stabilizer. Conversely a $W$-parabolic contained in $Q$ is a
$Q$-stabilizer, so is a product of its intersections with the $Q_i$.

Each nonempty open piece $\mathcal O\cap(T^*B\times M_R)$ is connected
and maps into a single leaf, since $\pi$ is locally an analytic Poisson
isomorphism. The stabilizer of a general base point identifies the target
as $L_R$ by Lemma~\ref{dense}. As $\pi$ is open, inverse image commutes
with taking closures. Removing the finitely many components missing
$\xi$ gives, near that point, the equality of reduced closed subvarieties
\[
 \pi^{-1}(\overline{L_P})=
 \bigcup_{\substack{[R]_Q:\ R\sim_W P\\q\in\overline{M_R}}}
        \mathcal O\cap(T^*B\times\overline{M_R}).
\]
The components are distinct and equidimensional: the $R$ have equal
rank and distinct leaves have distinct closures. Normalization commutes
with \'etale base change and separates the components of a reduced
variety. Products of normal complex varieties are normal. Thus, writing
$q_i$ for the cuspidal points of the $Q_i$ and $\nu_{S,G}$ for the
map defined inside the space for $G$, the fibre has cardinality
\begin{equation}\label{count}
     \sum_{[R]_Q:\,R\sim_W P}\prod_i
                   \#\nu_{R_i,Q_i}^{-1}(q_i)(\C).
\end{equation}

We justify that the count is constant all along $L_Q$. Each Hamiltonian
derivation coming from the ambient space restricts to the coordinate
ring $A$ of the leaf closure and lifts to its normalization $B'$.
For such a derivation $\delta$ the automorphism $\exp(t\delta)$
of $A[[t]]$ lifts uniquely to $B'[[t]]$. The latter ring is normal,
finite over $A[[t]]$ and has the same fraction field, since a common
nonzero denominator for $B'$ works coefficientwise. Modulo $t$ the lift
is the identity on $B'$ because it is so on $A$ and the fraction fields
agree. The linear coefficient gives the desired derivation.

Local analytic flows exist also on these singular spaces, by extending
the values of the derivations on ambient coordinates and using stability
of the defining ideals. For a finite fibre one can shrink time so all
lifts exist simultaneously. Properness of the finite map allows the
base neighbourhood to be shrunk so its inverse image lies in the chosen
neighbourhoods above. The flow and its inverse then give bijections of
the fibres.

The Hamiltonian fields of ambient regular functions span the
tangent spaces of the leaf, and their flows generate the connected leaf.
This proves constancy, including when the fibre is empty.

\subsection{A single cusp}\label{sec:onecuspidal}

It remains to compute the factors of \eqref{count} with $G$ irreducible,
$q$ its cusp. By Theorem~\ref{normprecise} the normalization is
$X_d(\Gamma,F)$. The isomorphism matches the quadratic functions $e,f$
and hence $h$. The torus fixes every point in the finite fibre over $q$,
and all must have relative Euler value zero. Conversely if $1\ne S<G$
and Corollary~\ref{zero} applies, each such relative fixed point maps to
a singular fixed point of Euler value zero: the proper closure misses
the smooth leaf. This proves
\begin{equation}\label{zerocount}
 \#\nu_{S,G}^{-1}(q)(\C)
      =\#\{\text{Calogero--Moser families of $\Gamma$ of Euler value zero}\}
\end{equation}
in these cases. Existence of a zero family amounts to \eqref{test},
whereas its uniqueness requires a further argument.

If $S=1$ the full space is normal and its cusp has Euler value zero.
If $S=G$ the assertion is immediate. At zero parameter the finite map
$(F\oplus F^*)/\Gamma\to (V\oplus V^*)/G$ is generically one-to-one
onto its image, by the generic stabilizer. Its source is normal and the
only point over zero is the origin. Here \eqref{test} is automatic.

\paragraph{Classical factors.}
Nonzero type $A$ has no cusp. In type $B_n$ with nonzero parameter vector,
write $\kappa,c_1,m,k$ as in Section~\ref{sec:cusps}. Having a cusp
forces $\kappa\ne0$ and $n=k(k+m)$. Since nontrivial permutation nodes
alone cannot contribute a cuspidal factor, $S=B_{s(s+m)}$ with
$0\le s\le k$, allowing the empty diagram. These leaves form a chain
\cite[Lemma~6.5]{BT} and their closures are normal \cite[Thm.~9.5]{Auto}.
In type $D_n$ with nonzero parameter one has $n=k^2$ and $S=D_{s^2}$
for $s=0$ or $2\le s\le k$. By \cite[Prop.~9.7 and Cor.~9.8]{Auto},
the closures for $s\ge2$ identify with the corresponding closures of
type $B$ at $m=0$. The involution in the finite quotient fixes these
closures pointwise, and taking invariants commutes with restriction to
a stable reduced closed subvariety. Thus here too the fibre is a single
point.

For a proper nontrivial pair the relative group acts by all signed
permutations on the remaining coordinates. In type $D$ a sign can be
compensated within the deleted coordinates. The diagonal reflection
parameter is $\kappa$ and the square of the axis parameter is
\[
      \bigl(m^2+4s(s+m)\bigr)\kappa^2=(m+2s)^2\kappa^2,
\]
taking $m=0$ in type $D$. Each deleted coordinate contributes two
crossing root lines with squared projection length one and squared
length two. This gives the formula by \eqref{coeff}. The remaining
rank is $(k-s)(k-s+m+2s)$, a cuspidal rank, which verifies \eqref{test}.

\subsection{The exceptional pairs}\label{sec:lastpairs}

The list below follows from the cusp calculation in
Section~\ref{sec:cusps}. Each entry denotes a single conjugacy class
of $S$ for the indicated $G$ and parameter. The $F_4$ parameters are
taken up to exchange, changes of sign and common scaling. When no
parameter is indicated, take nonzero equal parameters. Columns in the
last two positions correspond in order to the list in the second.
\begin{center}\small
\begin{tabular}{llll}\toprule
$G$ & $1\ne S<G$ & $\dim F$ & number over $q$\\\midrule
$I_2(2d)$, $d\ge3$, one zero class & zero-class $A_1$&1&0\\
$H_3$ & $I_2(5)$&1&0\\
$H_4$ & $I_2(5),H_3$&2,1&1,0\\
$E_6$ & $D_4$&2&1\\
$E_7$ & $D_4,E_6$&3,1&0,0\\
$E_8$ & $D_4,E_6,E_7$&4,2,1&1,1,0\\
$F_4$, $(1,1)$ & $B_2$&2&1\\
$F_4$, $(1,2)$ & $B_3$&1&0\\
$F_4$, $(0,1)$ & zero-class $A_1,A_2$&3,2&1,1\\
\bottomrule\end{tabular}
\end{center}

\paragraph{Relative lines.}
In each row of relative rank one, $-1$ belongs to $G$ and $\Gamma$
has order two. Each nonzero parameter can be chosen positive up to one
common complex scalar, and some nonzero-parameter reflection lies outside
$S$. Thus \eqref{coeff} is nonzero. Neither character gives a zero
Euler value. This recovers the missing incidence of $E_7$ by a different
argument.

\paragraph{Relative even ranks.}
If $\Gamma$ on $F$ is irreducible of rank $r$, let $p_t$ denote orthogonal
projection onto the normal line of a reflection $t$. Schur's lemma
and the trace give $\sum_t d_t p_t=(\sum_t d_t)I/r$. For the induced
Lie algebra action $D_j$ on $\bigwedge^j F$, the rank-one property gives
$\bigwedge^j t=I-2D_j(p_t)$. Hence
\[
       \sum_t d_t\bigwedge^j t=
              \left(1-\frac{2j}{r}\right)\left(\sum_t d_t\right) I .
\]
At $j=r/2$ each irreducible constituent has Euler value zero.

For equal nonzero parameters every projected wall gives a relative
reflection by Lemma~\ref{pole}. They generate $\Gamma$ by the chamber
argument of Lemma~\ref{stabilizer}. For irreducibility take $S$ standard.
The remaining simple roots project to a basis of $F$. Their Gram matrix
is the Schur complement in the original positive definite matrix with
nonpositive off-diagonal entries. Each connected block of the deleted
principal submatrix has strictly positive inverse entrywise, as one sees
by writing it as $\lambda I-A$ with $A\ge0$ and expanding the inverse
for sufficiently large $\lambda$. Thus old edges remain and paths
through deleted components give new nonzero inner products. The graph
stays connected, proving irreducibility.

The relative groups of rank two are therefore irreducible dihedral
groups for equal parameters. For $F_4$ at $(0,1)$ take the long roots
to have parameter zero and $S=A_2$ permuting coordinates $2,3,4$.
The reflections normal to $e_1$ and $(1,1,1,1)/2$ commute with $S$
and give distinct nonorthogonal mirrors in $F$; here and below the
$e_i$ are orthonormal coordinate vectors. Again the group is irreducible
dihedral. In every case the zero block is unique by Section~\ref{s:surfaces}.

For $D_4\subset E_8$ use roots $\pm e_i\pm e_j$ and half-sign vectors
with an even number of minus signs. Place $D_4$ on the first four
coordinates. In the last four the resulting directions are precisely
the $F_4$ mirror normals. A long mirror receives one full line, a short
mirror eight lines of projected length one. By \eqref{coeff} the parameter
ratio is $1:4$. There is a unique zero block.

\paragraph{Relative rank three.}
For $E_7$ impose $x_7+x_8=0$ in the preceding model, keeping the
same $D_4$. The axes in $F$ are
\[
 \frac{e_5+e_6}{\sqrt2},\quad\frac{e_5-e_6}{\sqrt2},\quad
 \frac{e_7-e_8}{\sqrt2}.
\]
Each receives one full line and each two-axis diagonal eight projections
of length one. Between the first two axes these come from the roots
joining the first four coordinates to $5,6$. The diagonals involving
the last axis come from half-sign vectors. The relative group is $B_3$
with axis and diagonal parameters $1,4$. The sum of the three sign
changes has eigenvalues among $3,1,-1,-3$. The other class sum acts
by integers since its scalar is a rational algebraic integer.
Every Euler value is therefore odd, and the fibre is empty.

For $F_4$ at $(0,1)$ the long roots are $\pm e_i\pm e_j$ and the short
ones are $\pm e_i$ and all half-sign vectors. Let $S$ be generated by the
reflection in $e_1-e_2$. Use axes
\[
 \frac{e_1+e_2}{\sqrt2},\quad\frac{e_3+e_4}{\sqrt2},\quad
 \frac{e_3-e_4}{\sqrt2}.
\]
Roots orthogonal to $e_1-e_2$ give the three axis and six diagonal
reflections. The relative group contains $B_3$ and has order
$1152/(12\cdot2)=48$ by transitivity on the twelve long lines.
The first axis receives $e_1,e_2$ and each of the others receives
two short half-sign lines whose first two coordinates have opposite
signs. Each projects with squared length $1/2$. Each diagonal receives
one full short line. The axis and diagonal parameters are thus $2,1$.

On a bipartition $(\lambda,\mu)$ the weighted class sum acts by
\[
 2\left(|\lambda|-|\mu|+\sum_{(i,j)\in\lambda}(j-i)
                             +\sum_{(i,j)\in\mu}(j-i)\right)
\]
by the sign-change weights and the symmetric group content formula.
Zero occurs precisely at
$((1,1,1),\varnothing)$, $((1,1),(1))$, $((1),(2))$ and
$(\varnothing,(3))$. Adding $2$ to the contents of $\lambda$ leaves
the combined multiset $\{0,1,2\}$ in each case. Thus they form one
block by \cite[Thm.~6.6]{BT}. This is the one exception of odd relative
rank in the list.

In each nontrivial test just made the relative group is Coxeter.
Changing the signs of class parameters amounts to twisting by a linear
character, since the ends of an odd Coxeter edge are conjugate. Thus the
test is independent of the square roots chosen in \eqref{coeff}.

\begin{proof}[Proof of Theorem~\ref{incidence}]
Section~\ref{sec:reduce} reduces the fibre count to \eqref{count},
a sum over $Q$-conjugacy classes with one factor for each $Q_i$.
By \eqref{zerocount} and the calculations of
Sections~\ref{sec:onecuspidal} and~\ref{sec:lastpairs}, a factor is
one when the Euler test holds and zero otherwise. Those calculations
identify the successful tests with conditions \textup{(i)}--\textup{(iii)}.
Thus the sum is $N(P,Q)$. Its constancy along $L_Q$ and surjectivity of
normalization give the asserted incidence criterion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{incintro}]
The count and equivalence are those of Theorem~\ref{incidence},
applied to the labels of the two leaves, which are unambiguous by
Theorem~\ref{coxresult}.
\end{proof}

\begin{cor}
Containment of parabolic labels characterizes the closure order for all
leaves if and only if no irreducible factor has one of the following
parameters:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_3,H_4,E_7,E_8$ at nonzero parameter;
\item $F_4$ at nonzero parameters of ratio $\pm2$ or $\pm1/2$;
\item $I_2(2d)$, $d\ge3$, with exactly one parameter zero.
\end{enumerate}
\end{cor}
\begin{proof}
Each listed factor supplies a relative line in the table. The missing
incidence persists under products by taking equal labels in all other
factors. For $E_6$ the only nontrivial proper occurring label is $D_4$.
In the remaining $F_4$ cases only $B_2$ or nodes of a zero class have
to be considered, with all inclusions allowed. The remaining dihedral
cases have no obstruction, and classical parabolics have classical
factors. Apply the theorem.
\end{proof}

\begin{example}[One branch and failure of normality]
For $D_4\subset E_6$, impose also $x_6=x_7$ in the model of $E_7$
above. In the basis $e_5,(e_6+e_7-e_8)/\sqrt3$ the projected root
directions are $(1,0)$ and $(1/2,\pm\sqrt3/2)$. Each receives eight
lines of projected length one. The relative group is $A_2$ at nonzero
equal parameter. The normalization is smooth, and the cusp has exactly
one preimage. Off the cusp the closure is a four-dimensional symplectic
leaf. If the closure were normal, it would be smooth and the top exterior
power of its Poisson tensor would be a nonzero section of a line bundle
vanishing just at an isolated point. This contradicts the principal
ideal theorem.
\end{example}

\begin{example}[Two branches]
For $W=\mathfrak S_5$ at zero parameter take the Young subgroups
$P,Q$ of block sizes $(2,1,1,1)$ and $(3,2)$, respectively.
A transposition lies either in the block of three or in the block of
two. The two possibilities are conjugate in $W$ and not in $Q$, and
both pass the test. Every point of $L_Q$ has two geometric preimages.
\end{example}

\section{Computations}\label{sec:computations}
The finite calculations compare partitions of labelled characters.
All indices start at one in the specified table order. For a check
$\mathcal P\preceq\mathcal Q$, assign to each label the least index
of its $\mathcal Q$-part. Each $\mathcal P$-part must then receive a
single index. For equality one compares the sorted lists of parts.
A spanning forest of Adams edges gives positive certificates for
connectivity, each edge being specified by its two endpoints, $d$
and the signed inner product in \eqref{link}.

\paragraph{Inputs.}
CHAMP \cite{Champ} supplies the CM and Rouquier partitions used in
Section~\ref{sec:small} and the Rouquier partitions for the icosahedral
groups. CHEVIE \cite{CHEVIE} supplies ordinary character tables,
factorizations of Schur elements and the Coxeter family lists.
We check compatibility using character orthogonality, class sizes
and the specialization of the Schur elements at one.

\paragraph{The exceptional groups.}
\begin{enumerate}
\item For $G_4$--$G_{15}$ and $G_{23}$--$G_{28}$,
Section~\ref{sec:small} compares the two CHAMP partitions on the
generic stratum for each group and on the union of the wall lists,
with the parameter reversal in \eqref{param}. The $18$ generic and
$652$ wall comparisons give refinement. In a separate test, applying
\eqref{newton} to the character columns connects all $1328$
nonsingleton CM parts occurring in these lists.
\item For $G_{16}$--$G_{22}$ the input in Section~\ref{sec:ico}
is the binary character list and the orbit orders. The normals
are primitive differences of Euler rows. The pairs left after
joining Adams edges are separated by determinants with
$t\in\{19,48\}$. This calculation uses no CM partition as input.

A separate check of the restriction argument uses the Rouquier parts
from CHAMP. For each class representative its word in generating
reflections gives the determinant and its reflection character gives
the trace. Together they determine the eigenvalues on $V$, hence the
values of every $B[k]$ by the tensor descriptions in
Section~\ref{sec:ico}. Matching the rows identifies every label.
Each Rouquier part lies in a single Adams component.
\item For $G_{29}$--$G_{37}$ Section~\ref{sec:schur} compares
the Schur partition $\mathcal D$ with the Adams components at eight
one-parameter representatives and at $31$ representatives for $G_{32}$.
The comparison uses the ordinary characters, exterior powers and
Schur factors of CHEVIE. Independently of the Schur factors,
Section~\ref{sec:pbw} evaluates the central characters on matrix
representatives. In $G_{32}$ this tests the generic point and all
$204$ Euler walls, including the $174$ on which the CM partition
does not change. In all $205$ cases the central characters give the
same partition as the Adams components.

A second implementation verifies the $39$ spanning forests and
recovers the same Schur partitions from the same character and Schur
data. In each case $\mathcal D\preceq\mathcal A_{10}$.
The second calculation detects an integral unit by the absolute
field norm and computes the Adams multiplicities modulo $65521$.
Their absolute values are at most $\dim V$, by Cauchy--Schwarz and
$|\Psi^d U(w)|\le\dim V$, so the residues determine the signed values.
\end{enumerate}

\paragraph{Coxeter groups.}
For Table~\ref{tab:components} the Adams components are formed from
ordinary characters before comparison with the Lusztig lists.
The root calculation of \eqref{read} gives the independent upper
bound on CM parts. As a check on the $E_8$ zero fibre, one can sum
the same terms in the Euclidean root model using twice the standard
coordinates. The degree-$70$ and degree-$2100$ rows then give
traces $0$ and $609638400$, hence scalars $0$ and $290304$.
These checks use the same character data. For Table~\ref{tab:f4}
one calculation uses only reflection traces and tensoring with the
reflection representation. Another computes restriction matrices for
all standard parabolics and the truncated images on the $41$ parameter
pieces of Section~\ref{sec:f4cusps}. The cuspidal sets agree label by label.

\paragraph{Arithmetic checks.}
In modular calculations, $65521$ is prime and the chosen images of the
roots of unity have their prescribed orders. Nonzero residues certify
nonvanishing. For the central characters a separation modulo the prime
is enough, since the reverse inclusion comes from Adams edges.
The checks of conjugating matrices and interpolation denominators in
Section~\ref{sec:pbw} precede this comparison.

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/01/README.md}{computational supplement on GitHub} gives the character data and programs for comparing families and testing cuspidality.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, writing and testing the code for the computations, and drafting and revising the manuscript.\par
}

\end{document}